\documentclass[11pt]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amssymb}
\usepackage[hidelinks]{hyperref}
\calclayout
\allowdisplaybreaks[1]
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}

\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\op}{\mathrm{op}}
\newcommand{\sgn}{\operatorname{sgn}}

\newcommand{\ket}[1]{\lvert #1\rangle}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\title[Entanglement guarantees in XOR games]{Exact entanglement guarantees\\ for pure strategies in XOR games}

\author{Abhinav Nigam}
\address{Independent researcher}
\thanks{ORCID \href{https://orcid.org/0009-0001-2329-6356}{0009-0001-2329-6356}.}
\date{30 December 2026}
\hypersetup{pdftitle={Exact entanglement guarantees for pure strategies in XOR games},pdfauthor={Abhinav Nigam}}
\begin{document}
\begin{abstract}
For a finite XOR game and a score threshold below its quantum value,
we determine the sharp fidelity guarantee for extracting a maximally
entangled state by local channels from a pure strategy meeting the
threshold. We also characterize when a strategy attains the worst-case
fidelity. For every target dimension, both questions reduce to finite
optimization even when the local dimensions are unrestricted.
The comparison rank has a polynomial bound independent of the question
counts. For algebraic inputs we obtain an exact decision procedure. Two blocks of Schmidt gaps suffice up to dilution.
For a Bell pair these are two odd gaps. At every unattained point we
determine the leading rank correction and the entropy cost through the
constant term. Scores on prescribed maximally entangled states determine
the error up to target-dependent factors. Even all their optimal
measurements can miss the exact guarantee, as two four-question games
show at rank 51. For CHSH we prove the pure fidelity line without
assuming optimal pairing for individual states and determine the exact
boundary at every sufficiently large rank cap.
\end{abstract}
\maketitle

\section{The question and the answer}
An XOR game has a quantum value given by a finite vector optimization.
The same reduction loses the state. Suppose that two devices sharing a
pure state play within a given loss of optimality. What squared fidelity
with a maximally entangled pair can one guarantee by local channels,
without communication? The question asks for an infimum over arbitrary
dimensions of a maximum over extraction maps. Even for CHSH the infimum
can fail to be attained.

We give a finite decision procedure for every such game, every maximally
entangled target and every positive algebraic loss budget with algebraic
game data. Theorem~\ref{th:finite} gives an explicit rank bound also
for real data. It tests the actual optimizers against a second possibility:
a bounded list of Schmidt amplitudes carrying only part of the mass,
with the missing mass supplied in a limit by perfectly playing states.
In the Bell case one need only optimize over two positive jumps in
the decreasing amplitude list, at odd positions, to obtain the value
up to this dilution. The proof controls what a pair of measurements
can do simultaneously on two nested subspaces. Theorem~\ref{th:escape}
computes how fast rank and entropy must grow at every unattained point.
These are state guarantees. We impose no requirement to recover the
measurements.

Fix a nonzero real matrix $K$ with finite question sets. Discard identically
zero rows and columns. A strategy uses finite-dimensional complex local
spaces of arbitrary size and binary measurements. Its raw score is
\[
 S=\sum_{xy}K_{xy}\Tr\big(\rho(A_x\otimes B_y)\big),\qquad
 \ell=\beta-S,\qquad \beta=\max S .
\]
Throughout, $\rho$ is pure unless otherwise indicated. The observables are Hermitian contractions. For questions sampled with
probabilities $|K_{xy}|/Z$, $Z=\sum |K_{xy}|$, the players win when their
answer product equals $\sgn K_{xy}$. Winning deficit is $\ell/(2Z)$.
The classical maximum $C$ of $S$ is the maximum over deterministic sign
lists. Put $\Phi_m=m^{-1/2}\sum_{a=1}^m\ket{aa}$ and
\[
 \Delta_m=\beta-\max S(\Phi_m).
\]
These are losses with the state prescribed. Replacing the prescribed state
by an arbitrary state of Schmidt rank at most $m$ changes the problem.
For the maximum at $\Phi_m$, compressing to the supports preserves the
score. Optimizing one side at a time gives reflections (Hermitian unitaries)
by taking spectral signs, including either sign at zero. Thus this is a
compact optimization on two lists of $m$ by $m$ reflections.

For a pure state $\psi$, let $D_d(\psi)$ be the infimum of
$\|(V_A\otimes V_B)\psi-\Phi_d\otimes\xi\|$ over local isometries
and normalized residual states, with tensor factors regrouped. The residual
may be entangled. The isometries can depend on the strategy. There is no
communication or selection of favorable outcomes. For integer $d\ge2$ set
\[
 E_d(e)=\sup_{\ell\le e}D_d(\psi),\qquad
 T_d(e)=\sup_{d\nmid m}\frac{1}{m}\min(1,e/\Delta_m).
\]
Here and below the minimum is one at $\Delta_m=0$, even at $e=0$.
Call $m$ forbidden if $d\nmid m$.

\begin{theorem}\label{th:main}
For every $K,d$ as above and $e\ge0$,
\begin{equation}\label{main}
 \frac{d-1}{d} T_d(e)\ \le\ E_d(e)^2\
 \le\ \frac{T_d(e)}{(1+d^{-1/2})\sin^2(\pi/(2d))}.
\end{equation}
Exact extraction at every optimum, strict positivity of every forbidden
$\Delta_m$, and $E_d(e)\to0$ as $e\downarrow0$ are equivalent. For
$0<\eta\le1/2$, $E_d(e)=O(e^\eta)$ holds exactly when
$\inf_{d\nmid m}m^{1/(2\eta)}\Delta_m>0$.
\end{theorem}

The constants depend only on $d$. Thus the prescribed scores determine
the order of the error. They can miss the exact curve even if one knows
\emph{all optimal measurements} at each prescribed dimension.
Theorem~\ref{th:pair} gives two four-question games with the same
classical and quantum maxima, the same normalization and the same
prescribed data. One has a piecewise linear squared-fidelity guarantee
with infinitely many corners. The other admits a strictly worse
fidelity at the same winning threshold. In the latter game every worst-fidelity strategy at that threshold has Schmidt rank 51.
Only four diagonal coefficients change. They have a constant total
contribution on every copied list of reflections on $\Phi_m$, but
on a nonuniform Schmidt list they penalize movement between different
amplitudes. This difference is detectable arbitrarily close to the
quantum maximum. Theorem~\ref{th:cubic} quantifies its possible size
for an inverse-square tail. Section~\ref{sec:arithmetic} gives a game with
exact Bell extraction at zero loss but no power bound for $E_2$.

For CHSH let $p=(2\sqrt2-S_*)/(2\sqrt2-2)$ and restrict to scores at
least $S_*$. Write $F$ for the best squared Bell overlap after local
extraction, and $F_R(p)$ for its minimum under a Schmidt rank cap $R$.
The infimum over all ranks is $1-p/2$ for $0\le p\le1$. At fixed
$1/3<p<1$ it is unattained, with
\[
 F_R(p)=1-\frac p2+\sqrt{\frac{p(1-p)}R}
          -(1+\sqrt2)\frac{1-p}R+O_p(R^{-3/2}).
\]
For $0\le p\le1/3$ a state of rank at most three attains the line.
For $1/3\le p\le1$ and all sufficiently large $R$,
Theorem~\ref{th:exact} compares $\Phi_3$ with one large amplitude and
a constant tail in dimension $R$ or, for even $R$, $R-1$.
Pair consecutive entries in decreasing order and optimize each pair. At large even $R$ each possibility
wins on an interval. The two finite-size branches then meet only once in
the interior beyond the plateau.

The proof first locates the large amplitude by retaining one row of
the prefix inequality \eqref{charge}. To resolve the shape of the tail
we compare unequal prefixes and match the sixteen classical sign
assignments. The error vanishes on the extremal lists. This permits
an exact comparison even for arbitrarily small changes in the last
entry. Section~\ref{sec:entropy} derives the associated resource costs.
Section~\ref{sec:examples} returns to the general problem, where
four questions per side are necessary for a positive odd profile
of inverse-square order.

\subsection{Comparison with earlier work}
The two-level block construction goes back to Gisin and Peres \cite{GP}.
We use the term individual-state conjecture specifically for the
optimality assertion in Bardyn et al.\ \cite[Eq.~(15)]{Bard}. They
give the ordered-pair fidelity unconditionally in Eq.~(14) and the
resulting line conditionally in Eq.~(16), with a warning about ordering
at finite dimension.
We prove the line unconditionally for pure inputs and quantify that
ordering constraint. The conjecture for each individual list is stronger
and remains outside our result. Kaniewski \cite{Kan} treats robust
extraction without the purity assumption. The examples in
\cite{CKS,Val} exclude our pure line for general mixed inputs.

The real-vector formulation and Clifford realization are classical \cite{Tsi}.
Slofstra \cite[Theorem 2.3 and Corollary 2.4]{Slo} characterizes optimal
strategies via a solution algebra and relates its representations to
entanglement. Divisibility in exact finite representations is a natural
corollary of that structure. Ostrev \cite[Theorem 3]{Ost} derives quantitative
relations from semidefinite slack. Ostrev and Vidick \cite{OV} study
entanglement costs of approximate play. Miller and Shi \cite[Proposition 3]{MS}
give a robustness criterion for binary-input tests. Zhao
\cite[Theorem 6.17]{Zh} characterizes full optimal-strategy self-testing
using uniqueness of the optimal correlation and even XOR rank.
Here a cross matrix records only product expectations. In particular an
odd rank need not prevent state certification.

Koide \cite{Koi} is especially close. His Theorem 1.1 optimizes over games
with given question budgets, at relative loss $\ell/\beta$. Lemma 2.3
gives the ordered block formula used below for powers of two, and
Proposition 2.4 uses dilution by direct sum. Theorems 3.4 and 4.3 estimate
block variance through spectral intervals and Clifford energy. He also
proves rates for particular fixed tests, including Theorems 6.1 and 13.1.
His Theorem 14.1 compares scores for a given state to a spherical game.
Our comparison theorem fixes one arbitrary game and uses its entire sequence
$(\Delta_m)$. We prove a two-sided bound for that game, including
nonunique optimal faces, without an approximate Clifford hypothesis.
The decision theorem goes further by optimizing compatible measurements
on two blocks and bounding their positions. We make no improvement
claim on optimal question budgets.

Vidick \cite[Theorem 3.1]{Vid} uses spectral projections for almost
synchronous strategies. Vernooij and Zhao \cite[Theorem 1.2]{VZ} lift
robust tests of perfect strategies for synchronous games from projective
maximally entangled strategies. Our proof uses \emph{squared gaps in
amplitudes} with no loss in the power, for a state-only question also
covering imperfect XOR optima. The arithmetic examples build on a
well-established interface between projections, dimension and nonlocal
correlations \cite{DPP,MPS}. Vol\v ci\v c \cite[Theorem A]{Vol}
uses four binary inputs to self-test maximally entangled states from
correlations depending on the target. Here we vary the prescribed
dimension at fixed score functional. For positive semidefinite XOR
matrices compare also the balanced games and synchronous bias in
\cite[Proposition 6.11 and Theorem 6.12]{Hel}. Our comparison concerns
the optimal score at \emph{each} pure state.

\subsection*{Methodology and author contributions}
Abhinav Nigam directed the investigation, selected the research
questions and comparisons, and set the priorities for verification.
GPT-6.3 Astra and OpenAI Codex were used extensively to discover results,
construct proofs and counterexamples, search and compare prior work,
write computational tests and Lean proofs, challenge the arguments in
separate reviews, and draft and revise the article. The mathematical
derivations and prose were substantially AI-generated. Lean checks
cover the finite prefix inequality in Schmidt coordinates for complex
binary contractions, the vector value as a least upper bound, selected
auxiliary statements, scalar spectral bounds under pairing hypotheses
and rational witness calculations. The reduction to Schmidt coordinates,
optimization over local extractors, the decision and nonattainment theorems, the complete matched-game proof, and finite-rank
and asymptotic arguments are mathematical proofs outside those checks. AI review
does not constitute independent human verification. The proofs require no empirical
data. Exact arithmetic tests and numerical checks of the asymptotic
formulas were also performed.

\section{A rectangular inequality}\label{sec:prefix}
The maximum $\beta$ equals the maximum of $\sum K_{xy}u_x\cdot v_y$ over
real vectors of norm at most one. To see the upper bound, purify the state
and apply the observables, taking real parts of inner products. One may
extend the vectors to unit length in separate extra directions. Conversely,
in real dimension $r$ take pairwise anticommuting Hermitian reflections
$\Gamma_i$ of size $2^{\lfloor r/2\rfloor}$. One construction uses $X,Y$
at each successive qubit preceded by $Z$ on all earlier qubits, and a
final all-$Z$ word if $r$ is odd, with Pauli matrices $X,Y,Z$ here only.
Use $\sum u_i\Gamma_i$ and the transpose of $\sum v_i\Gamma_i$ on the
maximally entangled state. The normalized trace inner products give the
claimed vector scores. The Gram optimization is compact.

\begin{lemma}[Loss on Schmidt prefixes]\label{lem:charge}
For sorted Schmidt amplitudes $s_1\ge\cdots\ge s_n>0$, $s_{n+1}=0$,
$g_j=s_j-s_{j+1}$, one has
\begin{equation}\label{charge}
 \sum_{j=1}^n j\Delta_j g_j^2\le\ell,\qquad
 \sum_{j=1}^n jg_j^2\le1 .
\end{equation}
Both coefficients one are sharp.
\end{lemma}
\begin{proof}
Use Schmidt bases, compress to the supports and put
$C_{ab}=\operatorname{Re}\sum_{xy}K_{xy}(A_x)_{ab}(B_y)_{ab}$.
There is no conjugate on the second matrix entry in this convention.
Then $S=s^TCs$. Write $R_{jk}=\sum_{a\le j,b\le k}C_{ab}$.
For fixed $a$ the sum over $b\le k$ is a vector score. Use the truncated
rows of $A_x$ and the conjugated truncated rows of $B_y$, of norm at most
one, and realify. Hence this sum is at most $\beta$. Columns give the other
bound, so
\[
 Q_{jk}=\min(j,k)\beta-R_{jk}\ge0.
\]
Further, $R_{jj}/j$ is the actual score of the prefix compressions on
$\Phi_j$. They are legal contractions, so $Q_{jj}\ge j\Delta_j$.
Expanding $s_a=\sum_{j\ge a}g_j$ on both sides gives
\[
 1=\sum_{j,k}\min(j,k)g_jg_k,\qquad
 \ell=\sum_{j,k} Q_{jk}g_jg_k.
\]
Drop off-diagonal terms. Equality in both holds for any optimizing
strategy on a prescribed $\Phi_m$.
\end{proof}

Positivity here is entrywise. Positive semidefiniteness alone would not
justify dropping the cross terms. In particular no rounding of all
compressions to a nested system of reflections is needed.

\subsection{Distance and proof of Theorem~\ref{th:main}}
Pad $s$ with zeros, average on consecutive blocks of length $d$ by
$\Pi_d$, and put $V_d=\|s-\Pi_ds\|_2^2$. The best overlap after local
isometries is $\|\Pi_ds\|_2$. Indeed the ordered singular-value trace
inequality bounds overlap by the dot product of the sorted lists, attained
in aligned bases. The allowed target lists are precisely the nonnegative
nonincreasing block-constant unit vectors, and the normalized projection
has these properties. Thus, as in \cite[Lemma 2.3]{Koi},
\begin{equation}\label{variance}
 D_d^2=2(1-\sqrt{1-V_d}),\qquad
 V_d\le D_d^2\le 2V_d/(1+d^{-1/2}),
\end{equation}
since $\|\Pi_ds\|^2\ge1/d$ by nonnegativity. The optimal squared fidelity
of the extracted factor is $1-V_d$, by projecting the output onto $\Phi_d$
and normalizing its residual. Local channels give the same optimum by
isometric dilation. In particular purified distance of the best output
from $\Phi_d$ is $\sqrt{V_d}$.

On a block the path Laplacian has first positive eigenvalue
$4\sin^2(\pi/(2d))$, by substitution of the cosine eigenvectors
$\cos(\pi h(a-1/2)/d)$ for $0\le h<d$, $1\le a\le d$.
Consequently
\[
 4\sin^2(\pi/(2d))V_d\le\sum_{d\nmid j}g_j^2\le 2T_d(e).
\]
For the second inequality split the indices according as $1/j\le T_d(e)$
or $e\le T_d(e)j\Delta_j$, using the mass bound on the first group and
the loss bound on the rest. At $e=0$ only zero-cost gaps survive.

For a forbidden $m$ take its optimizing strategy at weight
$p=\min(1,e/\Delta_m)$ and a perfect-score (that is, $\beta$-attaining)
strategy on $\Phi_D$ at weight $1-p$. Use a coherent direct sum with
amplitudes $\sqrt p,\sqrt{1-p}$ and block-diagonal observables. One can
take $D$ arbitrarily large and divisible by $d$ by repeating a Clifford
optimum. For $p>0$ the $m$ entries $\sqrt{p/m}$ come first for all large
$D$. The block containing the end of this plateau contributes in the limit
\[
 \frac{r(d-r)}{d}\frac{p}{m},\qquad r=m\bmod d .
\]
All remaining variance tends to zero. This proves the lower bound as a
supremum over finite strategies. A forbidden zero deficit already violates
exact extraction. Otherwise truncating the supremum at $m\le M$ leaves a
tail at most $1/M$, proving convergence. For the power criterion test
$e=\Delta_m$ when small, and conversely split at $m=e^{-2\eta}$.
The term $m=1$ forbids any faster power than $1/2$.\hfill$\square$

\subsection{A sharp slope and a finite-loss formula}
Let $W_d(e)=\sup_{\ell\le e} V_d$. Diluting any given strategy as above
shows that $W_d(e)/e$ is nonincreasing for $e>0$. Indeed at weight $p$
the variance tends to $pV_d$ even if the original last block was incomplete.
Thus the limiting ratio exists, and \eqref{variance} gives the same limiting ratio for $E_d^2$. This is a slope at zero only when exact extraction holds.

\begin{proposition}\label{prop:slope}
Let $\gamma=\inf_{m\ {\rm odd}}m\Delta_m$. For pure strategies
\[
 \lim_{e\downarrow0} W_2(e)/e=1/(2\gamma).
\]
We use $1/0=+\infty$. If a forbidden loss vanishes then $W_2(0)>0$.
If all are positive but $\gamma=0$, then $W_2(0)=0$ and the right
slope is infinite. If $\gamma>0$ is attained at $m$, then $W_2(e)=e/(2\gamma)$ for
$0\le e\le\Delta_m$. In particular, with at most two Alice questions
and $\beta>C$,
\[
 W_2(e)=\min\{1/2,e/[2(\beta-C)]\}.
\]
\end{proposition}
\begin{proof}
Here $V_2=\tfrac12\sum_{j\ {\rm odd}}g_j^2$ exactly. Use \eqref{charge}
for the upper bound and dilute each fixed odd $m$ for the lower, taking
the small-loss limit before the supremum. For two reflections one splits Alice into invariant spaces of dimension one or two
by diagonalizing their unitary product. Either reflection interchanges
conjugate eigenspaces and on real eigenspaces they agree up to sign.
In odd dimension there is a
common eigenline. On $\Phi_m$ it contributes at most $C/m$, and the
complement at most $(m-1)\beta/m$ by compression, even if Bob mixes
blocks. The vector optimum is achievable in dimension two by optimizing
Bob in Alice's span. Direct sums with a classical line attain the bound.
Thus $\gamma=\Delta_1=\beta-C$. The product strategy saturates $1/2$
thereafter.
\end{proof}

For CHSH, $\beta=2\sqrt2$, $C=2$. At score at least $S\in[2,2\sqrt2]$,
the infimum of the best pure Bell fidelity is therefore
\[
 1-\frac{2\sqrt2-S}{4(\sqrt2-1)}.
\]
This is exactly \cite[Eq.~(16)]{Bard}, obtained there conditional on
Eq.~(15). We do not prove the proposed formula (15) for the optimal score
of each Schmidt list. A product line plus a highly repeated optimum is
enough for sharpness of the envelope.

\section{A finite decision in arbitrary dimension}\label{sec:decision}
In this section normalize $Z=1$, dividing both $K$ and $e$ by the
original mass. We allow countably many Schmidt coefficients as well.
The block formula \eqref{variance} still holds by the singular-value
inequality for Hilbert--Schmidt operators (or finite truncation).
Local isometries can be extended on unused spaces by enlarging the
residual spaces. The prefix expansion is absolutely convergent:
for each pair of questions the absolute entrywise product of the two
matrices has row and column sums at most one, so use
$2s_as_b\le s_a^2+s_b^2$. Finite compressions therefore give the same
identities. In particular $0\le Q_{ij}\le2\min(i,j)$.

For a gap list $v$ put $S_v=\operatorname{diag}(\sum_{i\ge j}v_i)_j$,
$M_{ij}=\min(i,j)$, $m_v=v^TMv=\Tr S_v^2$, $G_v=v^TQv$ and write
$Q(v,w)=v^TQw$. We abbreviate a coordinate vector by its index in
bilinear forms. Write $b(v,w)$ for the inner product of the two amplitude
lists after subtracting means on consecutive blocks of size $d$. Thus
$q=b(g,g)=V_d$ for a normalized state. In the block starting at $ld+1$,
\[
 b(ld+r,ld+t)=\min(r,t)-rt/d\quad (1\le r,t\le d).
\]
Other blocks are orthogonal. Gaps at multiples of $d$ contribute zero.
Call a nonnegative gap list $x$ a direction if supported on one block
away from its last position, with $b(x,x)=1$. Write $h=ld+d-1$ for
its last allowed position and $s=\sum x_i$. The entry bounds give
\begin{equation}\label{size}
 d^{-1/2}\le s\le\sqrt d,\qquad h\le d m_x+d .
\end{equation}
Indeed the first $ld$ amplitudes are $s$. Let $G_v^*$ denote minimum
loss on the unnormalized list for finite $v$, and set
\[
 L(v)=\min(1/m_v,e/G_v^*),\qquad T=\sup_{x\ {\rm direction}}L(x).
\]
We use $+\infty$ for division by zero here. For $d=2$, $T=T_2(e)/2$.
In general $T$ uses whole blocks, and need not equal the scalar estimate
in Theorem~\ref{th:main}.

\begin{theorem}[Value and attainment]\label{th:finite}
For $e\ge e_0>0$, $e_0\le1$, put
\[
 Z_0=800d^5/e_0^2,\qquad B=\left\lceil d+2d(1+Z_0^2)/e_0\right\rceil .
\]
Then $W_d(e)$ is the larger of $T$ and the greatest feasible $q$ at
rank at most $B$, omitting the second term if infeasible. Only ranks
up to $B$ are needed for $T$. Every attaining spectrum has rank at most
$B$. Above $T$ the supremum is attained and every optimizer has gaps in
exactly two incomplete blocks and nowhere else. For Bell extraction
these are two positive odd gaps.

At algebraic inputs one can compute the exact value and decide attainment.
For fixed question counts and $d$, the value graph and attainment set
are semialgebraic on each such strip, with real parameters allowed.
\end{theorem}

\subsection{Two directions}
In fact for any $e\ge0$,
\begin{equation}\label{two}
 W_d(e)=\max\{T,\ \sup L(ax+cy)\},
\end{equation}
where $x,y$ are directions in distinct blocks and $a,c>0$,
$a^2+c^2=1$. For example in Bell units the formula reads
\begin{equation}\label{twoBell}
 2W_2(e)=\max\left\{T_2(e),\
 \sup_{\substack{i<k\ {\rm odd}\\ z>0}}
 \frac{1+z^2}{\max\{k+2iz+iz^2,\ \min(Q_{kk}+2zQ_{ik}+z^2Q_{ii})/e\}}
 \right\}.
\end{equation}
Here take $e>0$ and minimize over a \emph{single} pair of lists on
dimension $k$. Separate minimization of the three coefficients would
lose the compatibility of the measurements.

Allow mass $m_v\le1$ temporarily. Every such list of cost at most $e$
has $b(v,v)\le W_d(e)$. Indeed truncate the gaps, which only decreases
both mass and loss, and supply the missing squared norm by an arbitrarily
long perfect flat tail as in Section~\ref{sec:prefix}. The tail amplitudes
tend to zero and at most two blocks meet its endpoints. This proves the
lower bound in \eqref{two} and explains why the formula is a supremum.

For the converse truncate first and discard complete-block gaps. With
remaining centered square $q>0$, divide the gaps by $\sqrt q$ and freeze
the directions within each active block. Their coefficients $w_i>0$
have $\sum w_i^2=1$. The two forms $M,Q$ on these directions are
entrywise nonnegative. For either matrix $A$ and probabilities $u_i$,
\[
 \sqrt u^{\,T}A\sqrt u\le\sum_i u_i(Aw)_i/w_i .
\]
Apply the arithmetic-geometric mean inequality to each cross term.
Equality holds at $u_i=w_i^2$. Minimize the mass majorant on the simplex
subject to the loss majorant being at most $e/q$. The initial point is
feasible with mass at most $1/q$. A vertex uses at most two coordinates:
on three one can vary the weights preserving both their sum and linear
cost. Taking square roots now gives the required directions with actual
mass at most $1/q$ and cost at most $e/q$. Let the truncation grow.
This proves \eqref{two} without optimizing on an infinite simplex.

\subsection{An outgoing estimate}
The next step controls the effect of a second, much later, block.
It works even if the first list vanishes on part of the prefix.

\begin{lemma}\label{lem:out}
Let $x$ be supported through $h$, with $S_x=S$, $\|S\|_{\op}=s$.
For any $k>h$, $D=G_x-G_x^*$ and $\tau>0$,
\[
 |Q(x,h)-Q(x,k)|\le h\tau+\sqrt{8\pi D}\,hs/\tau .
\]
\end{lemma}
\begin{proof}
Absorb Bob's transpose, so the compressed square score uses
$\sum K_{ab}\Tr(S X_a S Y_b)$ for Hermitian contractions $X_a,Y_b$.
Write $U_a,V_b$ for their outgoing blocks in the original measurements,
mapping the first $h$ coordinates into the next $k-h$. Thus
$U_a^*U_a\le I-X_a^2$ and similarly for Bob. The difference on the left
before taking absolute values is $\sum K_{ab}\Re\Tr(U_a S V_b^*)$.

Use a common $(k-h)$ by $h$ matrix $G$ of independent standard circular
complex Gaussians with mean square modulus one. In an orthonormal
eigenbasis of $X_a$, write $\alpha=\|U_av\|$, $\sigma=\|Sv\|$ on vector
$v$. Keep the vectors with $\alpha\sigma\ge\tau$ in a projection $P_a$.
On those vectors add to $X_a$ the diagonal perturbation
\[
 C_a(v)=\frac{\tau\alpha}{2\sigma}
       \sgn\Re\langle U_av,G Sv\rangle ,
\]
zero elsewhere. Its modulus is at most $\alpha^2/2$, which fits inside
the distance to the nearer endpoint of $[-1,1]$. The perturbation is
centered and $\mathbb E[G S C_a]=\tau U_aP_a/(2\sqrt\pi)$.
Indeed $GSv/\sigma$ is standard and its real component along $U_av/\alpha$
has mean absolute value $1/\sqrt\pi$. Replacing $U_a$ by $U_aP_a$
in the difference costs at most $h\tau$, since each discarded summand
has modulus at most $\alpha\|V_bSv\|$ and $Z=1$.

Put $B_b=S\sum_a K_{ab}(X_a+C_a)S$. Bob's best response gives
\[
 \sum_b\mathbb E\Tr(|B_b|-Y_b B_b)\le D,\qquad
 \|V_b\sgn(B_b)\sqrt{|B_b|}\|_F^2\le2\Tr(|B_b|-Y_b B_b).
\]
The second inequality follows on each eigenvector from
$V_b^*V_b\le I-Y_b^2\le2(I\mp Y_b)$. Pair the matrices on the left
of the second inequality with $\Pi_b G\sqrt{|B_b|}$, where $\Pi_b$
projects onto the range of $V_b$. By cycling the trace, the sum of
expected real pairings is $\sum_b\mathbb E\Re\Tr(V_b^*G B_b)$,
or $\tau/(2\sqrt\pi)$ times the retained difference.
The sum of expected squared norms of the test matrices is at most
$h^2s^2$: use $\|B_b\|_{\op}\le s^2\sum_a|K_{ab}|$ and
$\mathbb E\|\Pi_bG\|_F^2\le h^2$. No independence of $B_b$ and $G$
is needed. Cauchy--Schwarz gives the claim.
\end{proof}

\subsection{Bounding the last position}
Product play gives $T\ge(1-1/d)\min(1,e)$. If $e\ge\beta-C$ the
product already gives the largest possible $q=1-1/d$, and equality
forces a product by positivity of the cross terms in the first block
average. Otherwise $e<1$. By \eqref{size} only blocks through
$d/T+d$ need be considered for $T$, so the maximum exists.

Take $T\le p\le W_d(e)$, $R=e/p\le2$. Suppose $zx+y$ with $x$ earlier,
$z>0$, has mass at most $(1+z^2)/p$ and loss at most $R(1+z^2)$.
If $m_y\le1/p$ the last position is already bounded. Otherwise
$m_x<1/p$, hence $G_x\ge G_x^*\ge R$. Therefore
\[
 D\le R/z^2,\qquad Q(x,y)\le R/(2z),\qquad h/R\le2d/e_0.
\]
Write $c=\sum y_j$ and let $h,s$ refer to $x$. Suppose $z>Z_0$.
Move the later gaps to a single gap of size $c$ at $h$. Mass can only
decrease. Centered square increases strictly, since $b(x,h)\ge s/d$
and $2zcs/d>1$. The resulting direction after rescaling has mass
strictly below $1/p$. Its loss per centered square must be at least $R$
by the definition of $T$. On expanding and using $Q_{hh}\le2h$ this gives
\[
 Q(x,h)\ge Rs/d-(R+2c^2h)/(2cz).
\]
Choose a position $k$ of $y$ with $Q(x,k)\le R/(2cz)$. Then
$Q(x,h)-Q(x,k)\ge Rs/(2d)$ because
$2d(1+c^2h/R)/(cs)< Z_0$ by \eqref{size}. Apply Lemma~\ref{lem:out}
at $\tau=Rs/(4dh)$. It follows that
\[
 z\le16\sqrt{8\pi}\,d^2h^2/(R^{3/2}s)
 \le64\sqrt{16\pi}\,d^{9/2}/e_0^2<Z_0.
\]
This contradiction bounds $z$. Thus the last position is at most
$d+d m_y\le B$.

One consequence will recur. If $m_x<1/p$ and $G_x=R$, let $j$ be
the last positive gap of $x$. Apply the same single-block comparison to
$x+t e_j$ for both signs of small $t$, writing $e_j$ for a coordinate
vector. Differentiation gives
\begin{equation}\label{contact}
 Q(x,k)=Q(x,j)=R b(x,j)>0 \qquad(k\ge j).
\end{equation}
The first equality uses Lemma~\ref{lem:out} at $h=j$ and $D=0$.

\subsection{Which bounds are attained?}
If $p>T$ is supplied by \eqref{two}, the pair has one direction of
mass below $1/p$ and one above. Indeed the positive mass cross term
requires a smaller one, and any direction of mass at most $1/p$ has
cost strictly above $R$. Vary the ratio $t$ of the smaller-mass to
the larger-mass coefficient down to a point with mass exactly $1/p$
per centered square. The excess cost before division by $1+t^2$ is
a quadratic with positive leading and nonnegative linear coefficient,
so feasibility persists. This gives a normalized strategy of rank
at most $B$. Compactness gives attainment if the supremum exceeds $T$.

To bound \emph{every} optimizer, set $p=W_d(e)$ and first consider
a possibly subnormalized optimizer of mass strictly below one.
Its loss must equal $e$ by scaling. Delete gaps at multiples of $d$:
the loss must still equal $e$, so the deleted terms had zero cost,
including their crosses. Divide by $\sqrt p$. Vary any two positive
squared block weights at fixed sum. The cost is concave in this variation
and has an interior minimum by the strict mass slack. Hence it is
constant, and the mutual cross coefficient is zero by strict concavity
of the geometric mean. This applies to every pair, including on
countable support (the sums involving any fixed coordinate converge).
Thus all active directions cost $R$. At least one has mass below $1/p$.
By \eqref{contact} no positive gap, even a deleted one, can follow its
last gap. Its rank bound $d/p+d$ therefore applies to the whole list.
In particular $p=T$.

Now take a normalized optimizer. Removing any complete-block gap
creates strict mass slack with unchanged $q$, and the preceding argument
also excludes deleted later gaps. If at least three blocks are active
and no such gap occurs, vary three positive squared weights along a
nonzero direction preserving their sum and first-order cost. Choose the
sign with nonpositive first-order mass. Cost cannot increase by concavity,
and mass strictly decreases by its positive cross terms. Take a small
step preserving support and apply the strict-slack result. It remains
to check one or two directions without complete gaps. Both cases
were bounded above.

The vector Gram program, finite direction optimizations and normalized
rank tests use polynomial equalities and inequalities in real and
imaginary parts. Quantifier elimination over real closed fields
\cite{BCR} gives the remaining assertions, including comparison of
endpoints and feasibility at the optimum. This is a decision procedure,
with no efficiency assertion. Finitely many semialgebraic pieces suffice
on each positive strip. Infinite changes may accumulate at zero, where
we make no algorithmic claim.\hfill$\square$

\subsection{Sharper cutoffs for a Bell pair}\label{sec:cut}
Still take $Z=1$. Write $t=T_2(e)$ and $r$ for the smaller number
of questions. For a joint distribution of two zero-mean sign lists
suppose $\sgn(K_{ab})\mathbb E[\xi_a\eta_b]\ge c>0$ on every nonzero
entry. The best $c$ is given by a finite linear program over sign pairs
(a common fair flip ensures centering). Always one can take
\[
 c=c_r=2^{1-r}\binom{r-1}{\lfloor(r-1)/2\rfloor}.
\]
Indeed take independent fair signs on the smaller side, and on the other
side the majority of these signs multiplied by the respective coefficient
signs, with arbitrary fixed signs at zero coefficients and fair ties.
Conditioning on the other $r-1$ signs gives the central binomial
probability, counting half the tie contribution at each adjacent total.

\begin{proposition}\label{pr:cut}
For $0<e<\beta-C$ a sufficient rank in Theorem~\ref{th:finite} is
the floor of the least of
\[
 \frac{1+1/(ce)}t,\qquad
 \frac{1+J^2}t,\qquad
 \frac1t+\frac{81}{4t^2},\qquad
 J=\max\{8,(1+\sqrt{3/2+r^{1/4}/\sqrt c})^2\}.
\]
In particular the second is $O(r/e)$ and the third $O(e^{-2})$,
independently of question counts in the latter estimate.
\end{proposition}
\begin{proof}
Here $t\ge e$. In Bell units single directions have mass $i$, strictly
increasing with position. The strict-slack argument bounds the last
position by $1/t$ in this case. It remains to treat a feasible pair
in \eqref{twoBell} with value at least $t$ and $k>1/t$. We may optimize
on this list with reflections. Write
\[
 Q=Q_{ii},\quad H=Q_{ik},\quad \delta=Q-i\Delta_i,\quad R=e/t .
\]
Then $i<1/t$, $Q\ge i\Delta_i\ge R$ and
\begin{equation}\label{eq:paircut}
 z^2\delta+2zH\le R\le Q,\qquad
 k\le 1/t-2iz+(1/t-i)z^2.
\end{equation}
Use the first $i$ columns $(X_a,U_a)^T,(Y_b,V_b)^T$ in block notation
after transposing Bob. Put $P=I-|X|$, $L=I-|Y|$,
$D=U^*U=I-X^2$, $E=V^*V=I-Y^2$ with setting labels suppressed.
The perturbations $X+\xi P,Y+\eta L$ are contractions. Their expected
gain on the prefix shows that
\[
 c\sum |K_{ab}|\Tr(P_aL_b)\le\delta .
\]
Since $D\le2P$, $E\le2L$, polar decomposition gives
$|\Tr(U V^*)|\le\|\sqrt D\sqrt E\|_1\le2\sqrt{i\Tr(PL)}$.
Thus $|Q-H|\le2\sqrt{i\delta/c}$. This already implies
$z^2\le4i/(c R)$: otherwise put $u=H/R$ and use
$(1-u)_+^2+2u\ge1$ in \eqref{eq:paircut}, with strict inequality
from the coefficients since $z>1$. Maximizing $i(1/t-i)$ proves
the first bound.

For the other estimates use the dual of the vector Gram program.
Strict feasibility (the identity Gram matrix) gives optimal slack with
diagonal blocks $\Lambda=\operatorname{diag}\lambda$,
$N=\operatorname{diag}\nu$ and off-diagonal block $-K$, of trace
$2\beta$. The diagonals are positive since unused questions have been
removed. Reciprocal rescaling gives equal sums $\beta$. Thus
$\Lambda^{-1/2}KN^{-1/2}$ is a contraction, and the $K$ pairing is
bounded by the product of the Frobenius list norms weighted by
$\lambda,\nu$. Write $a=\sum\lambda\Tr D$, $b=\sum\nu\Tr E$ here,
using setting indices implicitly. Applying the slack on the top squares
and on the full columns, respectively, gives
\[
 a+b\le2Q,\quad
 \|X-\Lambda^{-1}KY\|_\lambda^2+
 \|Y-N^{-1}K^TX\|_\nu^2\le4H .
\]
Indeed the normalized slack has spectrum in $[0,2]$ and the full-column
slack form is $2H$. Each residual square separately is at most $2H$
by expanding and using the contraction.

For $j=1,2$ let $A_j=\sum\lambda\Tr(DX^{2j})+\sum\nu\Tr(EY^{2j})$.
Perturb Alice alone by $X^{2j-1}D/2$, and similarly Bob separately.
Each gain is at most $\delta$. By the residual bounds,
\begin{equation}\label{eq:filter}
 A_1\le4\delta+2\sqrt{HA_1},\qquad
 A_2\le4\delta+\sqrt{HA_2}.
\end{equation}
Here $X^2D^2\le X^2D$ and $X^6D^2\le X^4D/4$ by scalar calculus.

Replacing $U,V$ in $Q-H$ by $UP,VL$ costs at most
$\sqrt{(a+b)A_1}$ by telescoping and dual contraction. Moreover
\[
 |\Tr(UPL V^*)|\le\sqrt{\Tr(PL)}\,\|\sqrt L V^*U\sqrt P\|_F
 \le\sqrt{\Tr(PL)}(\Tr D\Tr E)^{1/4}.
\]
The second factor is bounded by either outgoing Frobenius norm.
The entrywise absolute normalized matrix has operator norm at most
its Frobenius norm, at most $\sqrt r$. Thus
$\sum |K_{ab}|\sqrt{\Tr D_a\Tr E_b}\le\sqrt r\,Q$ (here $a,b$
are setting indices). Cauchy--Schwarz and \eqref{eq:filter} yield
\[
 |Q-H|\le\sqrt Q\left[
 r^{1/4}\sqrt{\delta/c}+\sqrt2(\sqrt H+\sqrt{H+4\delta})\right].
\]
For $z\ge8$ we have $H+4\delta\le Q/(2z)$, hence
$1\le(1/2+r^{1/4}/\sqrt c)/z+2/\sqrt z$. This proves $z\le J$.

Finally we show $z^2\le81i$. Assume $z\ge9$, orienting the game so
$b\le a$. Set $u=\sqrt{A_2/Q}$ and $v=\sqrt{H/Q}$. Then
\[
 u^2\le4/81-8v^2/9+uv\le4/81+9u^2/32.
\]
Replacing $U,V$ by $UD,VE$ now costs at most
$\sqrt{(a+b)A_2}<0.38Q$. The retained real pairing $W$ is greater than
$(1-1/18-0.38)Q>5Q/9$.

Use the Gaussian argument of Lemma~\ref{lem:out} with $S=I$ and
diagonal perturbation $\kappa d'^{\,3/2}\sgn\Re\langle Uv,Gv\rangle$,
where $v$ here is a unit eigenvector of $X$, $d'=\langle v,Dv\rangle$
and $\kappa=3/4$. This fits since
$\max_{0\le t\le1}(1+t)\sqrt{1-t^2}=3\sqrt3/4$. Thus
$\mathbb E[G C]=\kappa U D/\sqrt\pi$. With the same response $B$
as in that lemma, pair instead against $VV^*G\sqrt{|B|}$. Writing
$P'=(VV^*)^2$, we obtain
\[
 W^2\le(2\pi/\kappa^2)\delta
   \sum_{\rm Bob}\mathbb E\Tr(G^*P'G|B|).
\]
Indeed $VV^*V=VE$. For $J'=(|B|-\nu I)_+$,
$\|J'\|_F\le\|B-\nu Y\|_F$ by testing on the eigenvectors of $B$.
Centering the perturbation and using the one-sided residual and dual
contraction gives
$\sum_{\rm Bob}\mathbb E\|J'\|_F^2/\nu\le2H+\kappa^2a$.
By expanding in independent Gaussian columns,
\[
 \mathbb E\Tr(G^*P'G)=i\Tr P',\qquad
 \mathbb E\|G^*P'G\|_F^2=i(\Tr P')^2+i^2\Tr(P'^2)\le2i^2\Tr E.
\]
The diagonal second moment is $(\Tr P')^2+\Tr(P'^2)$.
Using $|B|\le\nu I+J'$ and weighted Cauchy--Schwarz now bounds
the sum by $i[b+\sqrt{2b(2H+\kappa^2a)}]$. Since $b\le Q$,
$ab\le Q^2$ and $2H\le Q/9$, we get $W^2\le25i\delta Q$.
This proves the claim by \eqref{eq:paircut}. Maximizing $i(1/t-i)$
again gives the last bound.
\end{proof}

\subsection{The linear order for fixed alphabets}
For every fixed $d$ and smaller question count $r$ the comparison rank
can also be bounded by $O_{d,r}(1/T)$, uniformly in the game. Here
$T$ is the single-block value for $V_d$. We give a limiting argument
for the order. Theorem~\ref{th:finite} supplies a separate explicit
bound independent of $r$.

Suppose, to the contrary, that in the last-position argument there are
pairs with $m_y>1/p$ and $z\to\infty$. Pass to a subsequence on which
the $d-1$ entries of $x$ relative to its block converge. Let $j$ be
the absolute position (possibly varying) of the last positive limiting
entry. Then $x_j\ge a>0$, the sum of later entries is $o(1)$, and
$Q_{jj}=O(R)$ by $G_x\le(1+z^{-2})R$. For $k$ chosen in $y$ as before,
$Q(x,k)=o(R)$. Move all gaps of $x$ after $j$ to $j$, giving $v$ with
$S=S_v$ the truncation of the amplitudes at $j$. Thus $aI\le S\le\sqrt d I$
on that prefix. Centered square cannot decrease: each removed amplitude
is below the mean in its block even after removal, since the first
amplitude there is at least $a$. Mass cannot increase. Comparing to $T$
and using $v\le(1+o(1))x$ entrywise gives
\[
 R\le G_v^*\le G_v\le(1+o(1))R,\qquad Q(v,k)=o(R).
\]

Use the notation of Proposition~\ref{pr:cut} at $j$, with contractions
allowed, so $U^*U\le D$, $V^*V\le E$. Write $A_0=\sum\lambda\Tr D+
\sum\nu\Tr E\le2Q_{jj}=O(R)$. Define
$B=S(\Lambda^{-1}KY)S$ on Alice's side. The one-sided residual bound
applied to the first $j$ columns through row $k$, weighted on the right
by $\sqrt S$, gives
$\|B-SXS\|_\lambda^2\le2\|S\|_{\op}^3 Q(v,k)=o(R)$,
since the slack on these columns is at most $2Q(v,k)$.
Optimizing Alice gives $\sum\lambda\Tr(D|B|)\le2(G_v-G_v^*)=o(R)$.
Replacing $B$ by $SXS$ costs $o(R)$ by Cauchy--Schwarz with $A_0$:
absolute value contracts Frobenius distance for Hermitian matrices
by expansion in the two eigenbases. But
\[
 d\Tr(D|SXS|)\ge\Tr(D(SXS)^2)
 \ge a^2\|XS\sqrt D\|_F^2\ge a^4\Tr(DX^2)
\]
by retaining the diagonal in an $X$ eigenbasis. Likewise on Bob's side,
so $A_1=o(R)$.

In $Q(v,j)-Q(v,k)$ replace $U,V$ by $UP,VL$. As before the cost is at
most $\sqrt{d A_0 A_1}=o(R)$ by dual contraction. The retained pairing
is bounded by $r^{1/4}\sqrt{A_0(G_v-G_v^*)/(2c)}=o(R)$:
use $\|\sqrt P S\sqrt L\|_F$ in the edge estimate and
$c\sum|K_{ab}|\Tr(S P_a S L_b)\le G_v-G_v^*$ by the same perturbation.
Consequently $Q(x,j)=o(R)$ too, since $Q(j,l)\le2Q_{jj}$ for $l>j$
by bounding the outgoing pairing by $A_0/2\le Q_{jj}$. Finally move
the gaps of $y$ to $j$ in $zx+y$, retaining the \emph{original} $x$.
As $b(x,j)\ge d^{-2}$, the same comparison that bounded $z$ gives
$Q(x,j)\ge R b(x,j)-O_d((R+Q_{jj})/z)$, a contradiction.

\subsection{Relative loss and an exactly linear interval}
Theorem~\ref{th:finite} also holds with the same $B$ for the
\emph{relative} allowance $\epsilon=e/\beta\ge e_0$.
Normalize $\beta=1$ instead of $Z=1$. In Lemma~\ref{lem:out} dilate
the two $k$-compressions to reflections with disjoint extra spaces
for the two parties. Use diagonal blocks $A,-A$ and both off-diagonal
blocks $\sqrt{I-A^2}$ on each enlarged space, extending by the identity
elsewhere. The new outgoing blocks have unchanged cross products and
$U^*U=I-X^2$. Thus
$\|U(I-P_a)S\|_F^2=\sum_{\rm discarded}\alpha^2\sigma^2\le h\tau^2$.
The vector bound with $\|V\|_F\le\sqrt h$ controls the discarded sum by
$h\tau$. For the retained part the dual contraction gives
$\sum_b\|B_b\|_F^2/\nu_b\le hs^4$ pointwise. By the Gaussian second
moment above,
$\sum_b\nu_b\mathbb E\|G^*\Pi_b G\|_F^2\le2h^3$.
Cauchy--Schwarz bounds the second test norm squared in the lemma by
$\sqrt2\,h^2s^2$ instead of $h^2s^2$. The resulting extra factor
$2^{1/4}$ in the bound on $z$ still fits $Z_0$. The bound
$Q_{ij}\le2\min(i,j)$ follows directly by the vector bound.

Fix an interval of such allowances and the same bound $B$ for all of
them. Suppose that at each allowance no strategy of rank at most $B$
is feasible. Then the worst infidelity is \emph{exactly linear}
there and unattained. Indeed in every retained direction the mass
constraint is inactive at the best dilution. One maximizes
$\epsilon/G_x^*$ over the same finite collection of compact domains.
Here and below the loss is in units of $\beta$.

For instance consider the complete family $\mathrm{CHSH}(2k)$ of
pair tests \cite{OV,Koi}. A uniform pair of distinct Alice questions
is chosen, Alice receives a uniform member, and Bob receives the pair
with an independent uniform choice of sum or difference. Only the
larger member with difference calls for opposite answers.
For $d=2^l$ there are absolute $c,c'>0$ such that, for $1\le l\le ck$
and $2^{-ck}\le\epsilon\le c'/l$,
\[
 W_d(\beta\epsilon)=C_{k,l}\epsilon,\qquad C_{k,l}\asymp l,
\]
where here $W_d$ refers to the original unscaled game. No state attains
this value. The slope can be found on directions of rank $O(d)$.

Indeed by \cite[Theorems 1.1 and 6.1]{Koi} and \eqref{variance},
$W_d(\beta\epsilon)\asymp l\epsilon$ on this range, and rank
$n\le2^{k/2}$ costs relative loss at least an absolute constant
times $1/(1+\log n)$ (round the rank cap up to a power of two).
The estimates suffice on finite states by \eqref{two}.
With $e_0=\epsilon$, $\log_2 B\le 11l+5\log_2(1/\epsilon)+O(1)$.
For small enough $c,c'$ this is below $k/2$ and too small for
feasibility, since $\epsilon\log(1/\epsilon)$ tends to zero.
Thus every point is unattained. At the left endpoint the optimizing
direction has $G_x^*\asymp1/l$ in relative units and
$G_x^*\gtrsim m_x/(1+\log h)$ by the rank penalty.
Since $h\le d(1+m_x)$, this forces $m_x=O(1)$. The same direction
therefore gives the same slope up to $c'/l$ by dilution, decreasing
$c'$ if necessary. Monotonicity of $W_d(e)/e$ proves equality.
This application uses the resource orders of \cite{Koi}. Its additional
conclusion is linearity with nonattainment.

\section{The cost of nonattainment}\label{sec:escape}
The finite test detects a second phenomenon. A worst guarantee may
require increasingly entangled states. We compute the first rank
correction and the entropy including its constant term for every
unattained point. Retain $q=V_d$ and write $p=W_d(e)$, $R=e/p$ with
$e>0$. Suppose $p$ is unattained. Consider the directions
\[
 \mathcal X=\{x:p m_x<1,\ G_x^*=R\}.
\]
For each such $x$ put $j=\max\operatorname{supp}x$,
$\mu_x=p m_x$, $c_x=2\sqrt p\,b(x,j)$ and
$H_x=-\Tr(p S_x^2\log(p S_x^2))$, with natural logarithms and
$0\log0=0$. Let $p_n$ be the best $q$ at rank at most $n$ and
$\mathcal H(\epsilon)$ the infimum of entanglement entropy at
$q\ge p-\epsilon$, always subject to the same score.

\begin{theorem}\label{th:escape}
The set $\mathcal X$ is nonempty and compact. With
$\mu=\max_{x\in\mathcal X}\mu_x<1$,
\begin{align}
 \lim_{n\to\infty}\sqrt n(p-p_n)
 &=\min_{x\in\mathcal X}c_x\sqrt{1-\mu_x},\label{eq:rankcost}\\
 \mathcal H(\epsilon)
 &=2(1-\mu)\log(1/\epsilon)
 +\min_{\mu_x=\mu}\{H_x+2(1-\mu)\log c_x\}+o(1).
 \label{eq:entcost}
\end{align}
\end{theorem}
\begin{proof}
Take any maximizing sequence, padding by zeros. Pass to a subsequence
converging entrywise in amplitudes and measurements. All finite
compressions of the limiting lists are contractions, defining bounded
operators. Limiting mass is at most one and cost at most $e$ by
nonnegativity of the rectangles. Centered square converges to $p$:
beyond a complete block ending at $h$ the sum of gaps is at most
$1/\sqrt{h+1}$ and the remaining centered square at most $d/(h+1)$.

The limit has mass strictly below one by nonattainment. The strict-slack
argument in Section~\ref{sec:decision} now identifies it. No complete
gap can occur, since increasing it would supply the missing mass at no
cost. All active directions cost $R$ and have zero mutual crosses.
None has mass at least $1/p$, since continuously transferring the
squared weights towards that direction would fill the mass at unchanged
cost and centered square. Thus \eqref{contact} leaves just one direction
$x$, with gaps $\sqrt p\,x$. This proves nonemptiness. The rank bound
\eqref{size} and compactness of the finite tests give compactness:
a limit of mass one would attain. Moreover $c_x$ is continuous on
$\mathcal X$. Along a sequence with fixed last position $l$ tending to
a direction ending at $j\le l$, take convergent optimizing measurements.
Then $R b(x_n,l)=Q_n(x_n,l)$ tends to $Q(x,l)=R b(x,j)$ by
\eqref{contact}. In particular the displayed minima exist.

Fix a complete block endpoint $h$ beyond all such supports. Keep
the gaps through $h$ in $v$ and write $\tau$ for the total of the
remaining gaps, the amplitude at $h+1$. Thus $\tau\to0$. The head has
strict mass slack and $G_v\ge R b(v,v)$ for all sufficiently late
members: otherwise scale its centered square to $p$, still at mass
less than one, and then slightly higher. Uniformly for $k>h$,
\[
 Q(v,k)=\sqrt p\,R b(x,j)+o(1).
\]
Indeed $G_v-G_v^*\to0$ by finite-dimensional continuity, so
Lemma~\ref{lem:out} gives the assertion from convergence at $h$.
The tail contributes at most $d\tau^2$ to centered square. Hence
\begin{equation}\label{eq:tail}
 p-q\ge(c_x-o(1))\tau,\qquad
 \sum_{i>h}s_i^2=1-\mu_x+o(1).
\end{equation}
At rank $n$ the last sum is at most $n\tau^2$. This proves the lower
bound in \eqref{eq:rankcost} along every such subsequence.

For entropy we need a rate for excess mass on the first $h$ entries.
If $p-q\le\epsilon$, then $\tau=O(\epsilon)$ and
$b(v,v)\ge p-2\epsilon$ for small $\epsilon$. Maximize $m_v$ over
the finite head tests with this centered-square constraint, $m_v\le1$
and $G_v\le e$. The maximum tends to $\mu$ by compactness and the limit
classification above. It is semialgebraic, so the excess is
$O(\epsilon^\alpha)$ for some $\alpha>0$ by one-variable semialgebraic
growth \cite{BCR}. Adding $\tau$ back to the first $h$ amplitudes costs
only $O_h(\epsilon)$ in mass. Each remaining probability is at most
$\tau^2$, so tail entropy is at least the tail mass times
$2\log(1/\tau)$. A limit with $\mu_x<\mu$ has strictly larger leading
coefficient. Otherwise \eqref{eq:tail} gives the stated lower constant
since head entropy tends to $H_x$ and the mass error times
$\log(1/\epsilon)$ vanishes.

Conversely append to $\sqrt p\,S_x$ a perfect flat tail of mass
$1-\mu_x$ and length a multiple of a fixed perfect dimension, with
block diagonal measurements. For tail amplitude $\tau$ the last gap
of the head decreases by $\tau$, and the only new gap is at the end.
Thus $p-q=c_x\tau+O(\tau^2)$, and entropy is exactly
$H_x+2(1-\mu_x)\log(1/\tau)$. Take the largest such length fitting
the rank cap, or the smallest giving
$\tau\le(\epsilon/c_x)(1-\sqrt\epsilon)$. This gives both upper bounds.
\end{proof}

For $d=2$ let $t=2p$. The possible heads have $i$ equal squared
amplitudes $t$, where $i$ is odd, $it<1$, $i\Delta_i=e/t$.
Thus the largest such $i$ gives both minima. In particular the leading
rank correction for squared Bell fidelity is $\sqrt{t(1-it)/n}$.

The hypothesis is nonvacuous for every game with $f=\beta-C>0$.
For $e<f$ sufficiently close to $f$,
$W_d(e)=b(1,1)e/f$ without attainment. Diluting a product gives the
lower bound. Otherwise take a sequence of actual strategies at least
at this bound as $e\uparrow f$. Then $q\to b(1,1)$, so $s_1s_2\to0$
by the block formula. Since $q\le d s_1^2$, we get $s_2\to0$.
Now $q=b(1,1)g_1^2+O_d(s_2)$ gives $g_1\to1$. Thus
$Q_{11}\to f$ and Lemma~\ref{lem:out} gives $Q(1,k)=f+o(1)$ uniformly
for $k>1$. In $\ell-fq/b(1,1)$ the first diagonal is nonnegative,
the crosses with the first gap contribute at least a positive constant
times $s_2=\sum_{k>1}g_k$, since $b(1,k)\le b(1,1)-1/d$, and the rest
costs at worst $O_d(s_2^2)$. This contradicts the assumed bound:
$s_2=0$ would itself require $e\ge f$.

For a Bell pair there is also a local description of ties.
Let $f_i=i\Delta_i$ and suppose $t=2W_2(e)$ is unattained. Redefine
$f=e/t$. Then $f=f_i$ for a least odd $i<1/t$. On $[e,f/i]$ we have
$2W_2(u)=u/f$ by dilution in the two directions. At an interior $u$
the only attaining spectra are flat of odd length $j$ with
$f_j=f$ and $u=f/j$, and each such list attains.
Indeed any attaining strategy uses the full budget by the strict slope.
For small changes to its positive gaps the normalized loss remains
in the interval. Hence before normalization $\ell-2fV_2$ has a local
minimum zero. Decreasing even gaps and varying pairs of squared odd
gaps as in Section~\ref{sec:decision} forces zero incident charges
on active even gaps, zero active crosses and every active odd diagonal
equal to $f$. If there is more than one gap, the first odd one, at $j$,
has $j<f/u$, forcing $f_j=f$ by the single-gap test. Then
\eqref{contact} excludes every later gap. Increasing an earlier even
gap until the mass is $u/e$, then normalizing, would attain at $e$.
This proves the description.

We next return to raw scores and determine considerably more for CHSH.

\section{When rank must diverge}\label{sec:rank}

Suppose $\gamma=\beta-C>0$ and
\begin{equation}\label{profile}
 j\Delta_j\ge\gamma\qquad(j\text{ odd}).
\end{equation}
This includes every two-by-many game with strict advantage. Write
$p=(\beta-S_*)/\gamma$ for a score threshold $S_*\in[C,\beta]$.
Let $F_R(p)$ be the minimum best Bell fidelity among pure strategies of
Schmidt rank at most $R$ scoring at least $S_*$. The minimum exists
whenever feasible, by compactness after compression. Denote the
unrestricted infimum by $F_\infty(p)$. The rank constraint concerns
the input only. For an individual admissible strategy put
\[
 x=s_1,\quad t=s_2,\quad g=x-t,\qquad
 q=2(1-F)=\sum_{j\ {\rm odd}}g_j^2,\quad z=p-q .
\]
By \eqref{charge} and \eqref{profile}, $q\le p$, and dilution of
a classical strategy gives $F_\infty(p)=1-p/2$. Thus $z=2(F-F_\infty(p))$.

\begin{theorem}\label{th:rank}
For $1/3<p<1$, no finite rank attains $F_\infty(p)$. For fixed such $p$,
\[
 F_R(p)=1-p/2+\sqrt{p(1-p)/R}+O_K(R^{-1}).
\]
If $\Phi_2$ attains $\beta$, rank three suffices on $0\le p\le1/3$,
and uniformly on $1/3\le p<1$,
\begin{equation}\label{transition}
 F_R(p)-(1-p/2)=
 \min\left\{\frac{p-1/3}{2},\sqrt{\frac{p(1-p)}R}\right\}
 \left[1+O_K\left(\frac1R+\sqrt{\frac{1-p}R}\right)\right].
\end{equation}
At $p=1$ a product state suffices.
\end{theorem}

\subsection{The first row}
In Lemma~\ref{lem:charge} put $b=C-C_{11}$. The first diagonal
entries of Alice and Bob are scalars $a_i,b_j\in[-1,1]$, so $b\ge0$.
Independently round each scalar to its own sign with probability equal
to its magnitude, and to a fair sign otherwise. For one nonzero entry
$K_{ij}$, couple the fair signs when both are free so that their product
favors this entry. All other cross expectations are unchanged and
the expected score is at most $C$. Thus
$|K_{ij}|(1-|a_i|)(1-|b_j|)\le b$.
The off-diagonal parts of the first rows have norms at most
$\sqrt{1-a_i^2}$ and $\sqrt{1-b_j^2}$. By Cauchy--Schwarz,
\begin{equation}\label{row}
 |R_{1k}-C_{11}|\le L\sqrt b,\qquad L=2\sum_{ij}\sqrt{|K_{ij}|}.
\end{equation}
This works also for complex entries. Retain the first row and column
of the loss expansion, and all other diagonals. Since
$\sum_{j\ge2}g_j=t$, completing a square gives
\begin{equation}\label{retained}
 \gamma z\ge b g^2+2gt(\gamma+b-L\sqrt b)_+
 \ge 2\gamma gt-L^2t^2 .
\end{equation}

\begin{proof}[Proof of Theorem~\ref{th:rank}]
The threshold $1/3$ arises from the next possible odd gap.
Retaining cross terms in the mass expansion gives
\begin{equation}\label{split}
 1\ge g^2+2gt+3(q-g^2),\qquad q\le g^2+t^2 .
\end{equation}
Hence $q>1/3$ forces $g>t$ and $g>1/\sqrt6$. In this regime
\eqref{retained} gives $z\ge c_K t$ for some $c_K>0$.
For $L\sqrt b\le\gamma/2$ use the second term of its first bound,
otherwise use the first term and $g>t$. Equality $q=p>1/3$
therefore forces $t=0$ and $p=1$.

Put $B=L^2/\gamma$. By \eqref{split} and \eqref{retained},
\[
 x^2\le p+(B+1)t^2,\qquad t\ge\sqrt{(1-p)/(R+B)} .
\]
Also $\sqrt p-g=(z+q-g^2)/(\sqrt p+g)=O_K(z)$.
Thus $z\ge 2\sqrt p\,t-O_K(zt)$ and
\begin{equation}\label{branch}
 z\ge\frac{2\sqrt{p(1-p)}}{\sqrt{R+B}+C_K\sqrt{1-p}}
 \qquad(q>1/3)
\end{equation}
for a fixed $C_K$. If $q\le1/3$ simply use $z\ge p-1/3$.

For the reverse estimate put squared mass $p$ on a product line and
$1-p$ on an optimal $\Phi_D$, using a coherent direct sum and block
measurements. Take $D$ the largest multiple of a fixed even optimal
size with $D\le R-1$. For $p\ge1/3$ and $D\ge2$ the product amplitude
comes first. Both the first and the last odd gaps count, giving
\begin{equation}\label{flat}
 F=1-p/2+\sqrt{p(1-p)/D}-(1-p)/D .
\end{equation}
If $\Phi_2$ is optimal and $p\le1/3$, use $D=2$ with the Bell amplitudes
first. This gives $q=p$. The strategy at $p=1/3$ is feasible for all
weaker thresholds. These bounds prove the assertions.
\end{proof}

For each fixed $R\ge3$ with optimal $\Phi_2$, there is an interval to the right of $1/3$ where
$F_R=5/6$. Any sequence
approaching the line at fixed $1/3<p<1$ has $x^2\to p$ and $t\to0$.
It has one large coefficient and a tail of mass tending to $1-p$.
This concerns nearly attaining the \emph{worst} fidelity.
Even the best possible CHSH score is attainable with rank two.

\subsection{Where the line can be attained}
A version of the first-row argument classifies all contacts with the
line, even when the smallest odd cost occurs above dimension one.
In this subsection put
\[
 c_i=i\Delta_i,\quad c=\inf_{i\ {\rm odd}}c_i>0,\quad
 J=\{i\ {\rm odd}: c_i=c\},\qquad m=\min\{i:\Delta_i=0\}.
\]
Use score threshold $\beta-cp$ for $p\ge0$, with $q,F_R$ as before.
The integer $m$ is even.

\begin{theorem}\label{th:contacts}
If $J$ is empty then $\sup q<p$ for $p>0$. Otherwise put
$j_0=\min J$, $p_0=1/(m+j_0)$. Then $\sup q=p$ precisely on
$[0,1/j_0]$, and $q=p$ is attained precisely on
\[
 [0,p_0]\ \cup\ \{1/j:j\in J\}.
\]
At a fixed point $p$ of nonattainment on the line put
$j_*=\max\{j\in J:jp<1\}$. Then
\[
 F_R(p)=1-p/2+\sqrt{p(1-j_*p)/R}+O_{K,p}(R^{-1}).
\]
\end{theorem}
\begin{proof}
A tight $\Phi_j$ block with $j$ entries $\sqrt p$ followed by an
optimal block of size $L$ a large multiple of $m$ gives $q\to p$
when $jp\le1$. For $p\le p_0$ place the optimal block of size $m$
first and use $j_0$ for the last block to attain equality. A single
tight block handles $1/j$.

Put $b_i=Q_{ii}-c_i$. For $k>i$,
\begin{equation}\label{edge}
 Q_{ik}\ge c_i+b_i-L_K\sqrt{i b_i},\qquad L_K=2\sum\sqrt{|K_{xy}|}.
\end{equation}
Indeed fix a nonzero entry and let $X,Y$ be the two corresponding
compressions, with Bob transposed. Round eigenvalues as in the first-row
argument, sharing one fair sign for all free choices on $X$ and
its signed copy on $Y$ with independent freedom indicators.
Only that edge changes in expectation. Thus
$|K_{xy}|\Tr((I-|X|)(I-|Y|))\le b_i$.
The outgoing blocks $V,U$ satisfy $V^*V\le2(I-|X|)$ and its analogue.
Consequently $|\Tr V^*U|\le\sqrt i\,\|UV^*\|_F
\le2\sqrt{i b_i/|K_{xy}|}$ by trace monotonicity, proving \eqref{edge}.

Fix $p>0$ and suppose $z=p-q\to0$, allowing exact equality.
Subtract $cq$ from the loss expansion. All terms left are nonnegative
and sum to at most $cz$. Some odd $g_j$ stays bounded below along
a subsequence with fixed $j$, since $\sum_{i>N}g_i^2\le1/(N+1)$.
Thus $j\in J$, $b_j=O(z)$, and $t=s_{j+1}=O(z)$ by \eqref{edge}.
For earlier odd $i$ either the diagonal excess is bounded below or
$Q_{ij}\ge c/2$ by \eqref{edge}. Hence $g_i^2=O(z)$,
$g_j^2=p+O(z)$ and $jp\le1$. This proves the supremum assertions.

For $p>p_0$ we have $j<m+j_0$. Now each earlier even $i$ also
has $g_i^2=O(z)$. Indeed if $Q_{ii}=0$, all its compressed
observables are reflections. To see this, use the vector maximum
on their normalized matrix entries. A vector of norm below one
would have zero response against the opposite list. Extending that
vector to unit length in a new orthogonal direction leaves the score
unchanged but strictly increases the length of a response on the
opposite side, contradicting optimality. Thus the compressions have
$\Tr X^2=i$ and cannot couple
to the complement. This forces $Q_{jj}\ge c_{j-i}>c$ since
$i\ge m$ and $j-i<j_0$. By compactness in dimension $j$, $Q_{ii}$
is bounded below when $b_j$ is small. At equality only $g_j$ remains,
so $p=1/j$.

Off the attainment set put $b^2=\sum_{i<j}g_i^2$. The earlier bounds
pay a positive constant times $b^2$. Keeping also $b_jg_j^2$ and the
cross terms from $j$ to later indices, complete a square using
\eqref{edge} to obtain
\[
 z\ge a b^2+2\sqrt p\,t-O(z^2),\qquad a>0.
\]
The first $j$ amplitudes are $\sqrt p+O(b+z)$, so
$Rt^2\ge1-jp-O(b+z)$. The construction with $j_*$ permits
$z=O(R^{-1/2})$ at the optimum. Insert this estimate and absorb
$O(b/\sqrt R)$ into $a b^2+O(1/R)$. Since $j\le j_*$ the result
follows. All bounds are uniform over the finitely many possible $j$.
\end{proof}

Return to $\mathrm{CHSH}(2k)$ with uniform question sampling as
above. Put $D=2^k$. Averaging the odd bound for each pair gives
$c_i\ge c_1=1/\sqrt2-1/2$ on odd ranks. Also $m=D$.
Indeed equality in every pair requires the normalized sums and
differences of the corresponding reflections on a perfect flat state
to be reflections, by equality in the vector bound. Thus the $2k$
Alice reflections anticommute. The $k$ commuting reflections obtained
by multiplying successive pairs by $\mathrm i$ have equal joint
eigenspace dimensions, since one generator from each pair flips
just that sign. Conversely the Clifford construction suffices.
At $p=1/(D+1)$ every attaining spectrum is flat of rank $D+1$:
there is a single terminal odd gap by \eqref{edge}, at position at
most $D+1$, and any earlier even gap must be at least $D$, leaving
no mass for it. Thus even the smallest optimizing rank can have
order $1/e$ with only $O(\log(1/e))$ questions on the smaller side.

For four Alice questions the situation can be made entirely explicit.

In complex dimension three choose three lines given by positive eigenvectors
of Pauli $X,Y,Z$ in a plane. Take a unit vector $v$ there with Bloch
vector $(1,1,1)/\sqrt3$. The fourth line is spanned by
$\sqrt a\,v+\sqrt{1-a}\,e_3$, $a=(1+1/\sqrt3)^{-1}$.
All squared overlaps are $1/2$. Reflections about the lines
anticommute on each pair's span, leaving one scalar direction.
Bob can therefore attain each odd bound on $\Phi_3$.
The exact set is $[0,1/5]\cup\{1/3,1\}$, and $j_*$ jumps from
three to one across the isolated point $1/3$.

\subsection{The first three ranks for CHSH}
Here $K=\left(\begin{smallmatrix}1&1\\1&-1\end{smallmatrix}\right)$, $\beta=2\sqrt2$ and $C=2$. Rank one is feasible only at $p=1$.
For rank two, $F_2=(1+\sqrt{(S_*/2)^2-1})/2$. Indeed for amplitudes
$x,t$ the Pauli correlation matrix of the unnormalized pair is
$\operatorname{diag}(2xt,-2xt,x^2+t^2)$. The Bob sum and difference
have orthogonal directions with lengths twice a cosine and a sine.
Optimizing Alice and the angle gives twice the square root of the sum
of the two largest squared singular values, hence
\begin{equation}\label{pair}
 2\sqrt{(x^2+t^2)^2+4x^2t^2}.
\end{equation}
This dominates a scalar setting, which makes one side commuting.
The formula agrees with the two-qubit criterion of \cite{HHH}.

For rank at most three with last squared amplitude $r$, the maximum
score is \eqref{pair} plus $2r$. Optimize by reflections and remove a
common scalar line on Alice. Its score is at most twice its weight.
On the remaining plane the squared amplitudes are bounded termwise by
$x^2,t^2$ by interlacing of the compressed marginal. The advantage
of \eqref{pair} over twice the weight is increasing in each squared
amplitude by differentiation. Pairing the two largest amplitudes
attains this bound.

For $p\ge1/3$ the exact rank-three answer is
\[
 F_3(p)=\begin{cases}
 5/6,& S_*\ge (1+\sqrt{41})/3,\\
 (1+u)/2,& S_*<(1+\sqrt{41})/3 ,
 \end{cases}
\]
where in the second case $u\in[0,2/3)$ uniquely solves
\[
 S_*=2r(u)+2\sqrt{(1-r(u))^2+u^2},\qquad
 r(u)=(1-\sqrt{1-2u^2})/4 .
\]
To beat the plateau requires $u=2xt<2/3$. The score at fixed
$u$ increases with $r$. As $r\le t^2\le (1-r)/2$,
$u^2\ge4r(1-2r)$ with $r\le1/3$. Thus $r\le r(u)$, attained
at $t^2=r$. The resulting score increases strictly from two to the
stated limiting threshold.

This ordering issue matters historically. In \cite[Lemma 5.6,
Eq.~(5.59)]{McK}, the proposed saturating state has squared amplitudes
$p,(1-p)/2,(1-p)/2$. At $p=1/2$, sorting gives $F=1/2+1/(2\sqrt2)$
instead of $3/4$. Pairing the two largest amplitudes also raises
the raw score from $1+\sqrt2$ to $(1+\sqrt{17})/2$. Its advertised fidelity at the given weights holds
for $p\le1/3$ and at $p=1$. Bardyn et al.\ \cite[after Eq.~(16)]{Bard}
explicitly flag the ordering constraint and allow growing dimension.
\section{The cost of perturbing a flat tail}\label{sec:flat}

For the rest of the rank analysis we specialize to CHSH with signs
$(+,+,+,-)$ in row order and questions $0,1$. Transpose Bob's matrices
into Alice's Schmidt coordinates. For an unnormalized real diagonal
list $D$, the score and loss are $\sum K_{ij}\Tr A_i D B_j D$ and
$\beta\Tr D^2$ minus this score. Put
\[
 D_*(x,t)=\beta(x^2+t^2)-2\sqrt{(x^2+t^2)^2+4x^2t^2}.
\]

\begin{lemma}\label{lem:flat}
On an even list $x,t,\ldots,t$ with $x\ge t\ge0$, the minimum raw
loss relative to $\beta$ times the mass is $D_*(x,t)$.
\end{lemma}
\begin{proof}
We use half scores for this proof and put $b=\sqrt2$. Take maximizing
reflections. Let $c_0$ be the half score on the first diagonal entry,
$c=\max(1/b,c_0)$ and $\eta=b-c-\sqrt{1-c^2}$.
We claim the losses of the first square, the first full row and the
full square in the rectangular expansion are at least
$b-c,\eta,2\eta$, respectively.

For the row, weight the first coordinate by $L\ge1$ and leave the rest
unchanged. In realified coordinates the diagonal entries lie on one
real line. The weighted half score is at most $\sqrt{L^2+1}$.
Indeed the Bob row vectors are unit vectors, so their half-sum and
half-difference are orthogonal with squared lengths summing to one.
Cauchy--Schwarz bounds the score by the square root of the sum of the
two squared stretch factors in these directions. Take
$L=c/\sqrt{1-c^2}$, by a limit at one. Subtract $(L-1)c_0$
to get the row bound, using $L=1$ if $c_0<1/b$.

For the full square decompose each local pair of reflections into
lines and planes. Write $a_i,b_j$ for the sines of the angles between the Bloch
vectors, with zero on lines. The half CHSH operator on a block pair
has norm $\sqrt{1+a_i b_j}$ by squaring. Its absolute product-state
value is bounded by
\[
 M(a_i b_j),\qquad M(z)=\sqrt{(1+\sqrt{1-z^2})/2}.
\]
Indeed on two planes the real coefficient matrix in the two Bloch
spans has Frobenius norm one and absolute determinant $a_i b_j/2$,
so its larger singular value is $M(a_i b_j)$. A line gives the classical
bound. Hence $c\le M(z)$ for $z=(\min a_i)(\min b_j)$.

On the unnormalized identity vector the joint block weights
$\Tr(E_i F_j)$, in transposed coordinates, have row and column sums
equal to the corresponding block sizes. Split them evenly among
that many copies of each row and column to get a doubly stochastic
matrix. Its weighted sum of $\sqrt{1+a_i b_j}$ is maximized by pairing
sorted sines, by permutation decomposition and the positive mixed
derivative. Both minima occur at least twice, since the number of
lines on each side is even. Thus the full loss is at least
$2(b-\sqrt{1+z})\ge2\eta$ by
$M(z)+\sqrt{1-M(z)^2}=\sqrt{1+z}$ and monotonicity.

Putting the three estimates together gives half loss at least
\[
 (x-t)^2(b-c)+2t(x-t)\eta+2t^2\eta
 = (x^2+t^2)(b-c)-2xt\sqrt{1-c^2}\ge D_*(x,t)/2.
\]
Pair the first two entries and use ideal pairs elsewhere for equality.
\end{proof}

On an odd list of length at least three the answer is
$D_*(x,t)+\gamma t^2$. Indeed remove a common scalar line on Alice.
By interlacing the residual list is $y,t,\ldots,t$ with $y\le x$.
The advantage over twice the mass on the first pair increases with $y$.
The scalar line adds no advantage. The bound is attained by leaving
the final entry unpaired.

\subsection{Unequal tail prefixes}
Write the list as $1\oplus rD$ with
$D=\operatorname{diag}(d_1,\ldots,d_n)$, $1=d_1\ge\cdots\ge d_n\ge0$. With $d_{n+1}=0$ put
\[
 a_j=d_j-d_{j+1},\qquad W=\sum_{j\ {\rm even}}a_j^2,\qquad
 \mu=1-\sum_j a_j^2 .
\]
The shift to even gaps reflects removal of the first amplitude.

\begin{lemma}\label{lem:point}
For $0\le r\le1/64$ the loss on this list satisfies
\begin{equation}\label{sharpcost}
 \ell\ge D_*(1,r)+\gamma Wr^2-1508\mu r^4 .
\end{equation}
\end{lemma}
\begin{proof}
Take maximizing reflections and polarize the quadratic loss on
$1\oplus rD=\sum a_j(1\oplus rP_j)$, where $P_j$ are tail prefix
projections. The diagonals were just computed as lower bounds.
The weight of unequal ordered pairs is $\mu$. For $P=P_j\le Q=P_k$,
$j<k$, the mass in the bilinear form is $1+jr^2$. We show that the
polarized loss is at least
$\gamma-(4-\gamma)r^2-1500r^4$. This suffices since
$D_*(1,r)\le\gamma-(4-\gamma)r^2+8r^4$ by squaring.

For a reflection with first entry $a$ write the rest of its column as $\sqrt{1-a^2}\,u$. Its tail compression is $-a$ on $u$ and a
reflection on $u^\perp$. Thus it is the mean of tail reflections obtained
by putting $-\sigma$ on $u$, for a sign $\sigma$ of mean $a$.
If the column vanishes, append a zero-amplitude coordinate with that
prescribed sign on the tail. This can be done simultaneously for the
four observables. Let $u_i,v_l$ be these directions for the two sides.
Take $T=(P+Q)/2$ and $k_{il}=K_{il}\operatorname{Re}\langle u_i,Tv_l\rangle$.
Extend projections by zero on any added coordinates.

Draw the four top signs independently, with their prescribed means. Write
$P_\omega$ for the probabilities on the
sixteen assignments. Call a cell unsatisfied if its signed product is
negative. Good assignments have one such cell and score two. Bad ones
have three and score minus two. Let $\rho$ be their total bad mass.
The original tail score is the average for the randomized tail
reflections, by independence. For a good assignment $\omega$ with
unsatisfied cell $e$, multiply the two lists by their respective
top signs and permute the questions to put $e$ last. The transformed
game has its unique minus there, and both corresponding tail
reflections have eigenvalue $-1$ on their distinguished directions.
For each draw let $S_{PQ}$ be its tail score
$\operatorname{Re}\sum K_{il}\Tr A_i P B_l Q$, at most $\beta j$.
On a good draw with distinguished directions $u,v$ we claim
\begin{equation}\label{recttail}
 S_{PQ}+4|\langle u,Tv\rangle|^2\le\beta j+4-\gamma .
\end{equation}

Work in transformed coordinates. Set $U=uu^*$, $H=A_1+U$,
$J=B_0+B_1$, $N=B_0-B_1$, $L=I-B_1\ge2vv^*$. For $a=Pu,b=Qu$,
\[
 4|\langle u,Tv\rangle|^2\le2\langle Tu,L Tu\rangle
 \le 2\operatorname{Re}\langle a,Lb\rangle+\|a-b\|^2 .
\]
This follows by expansion at the midpoint and $L\le2I$. The left side
of \eqref{recttail} is therefore at most
\[
 1+\|a\|^2+\operatorname{Re}\Tr\big((A_0-U)P J Q+H P N Q\big).
\]
Compute rows in an orthonormal basis of $P$ with one vector along
$a$, choosing any unit vector if $a=0$. On each other row $e$ the
Alice vectors $Q(A_0-U)e,QHe$ have norms at most one. The squared
norms of $QJe,QNe$ sum to at most four. Thus each such row costs
at most $\beta$. On the distinguished row the Alice norms are at
most $1+s,\sqrt{1-s^2}$, respectively, with $s=\|a\|$, since
$H^2=I-U$. Including the two scalar terms gives
\[
 1+s^2+2\sqrt{2+2s}\le6=\beta+4-\gamma ,
\]
as claimed. Denote the nonnegative slack in \eqref{recttail} by
$\Delta_\omega'$ on good draws, setting it to zero on bad ones.

\smallskip
\noindent\emph{Matching the signs.}
For an unsatisfied cell flip both endpoint signs. This preserves its
status and toggles the two adjacent cells. It pairs each good assignment
with a distinct bad assignment, in a bijection denoted by
$\omega\mapsto G(\omega)$ from bad to good. The matching cell is
$e(\omega)$, opposite the unique satisfied cell of the bad assignment.
There are also eight unordered bad--bad edges $\mathcal B$.
Per cell, summing $\sqrt{P_\omega P_{\omega'}}$
over its unordered flips on which it is unsatisfied gives
$\sqrt{1-a_i^2}\sqrt{1-b_j^2}/4$: sum over the other signs. Here $a_i,b_j$ are top entries.
Put $b_\omega=\sqrt{P_\omega}$ on bad draws and
$c_\omega=\sqrt{P_{G(\omega)}} k_{e(\omega)}$.
With $e'$ the flip cell, the cross score is $8r(\langle b,c\rangle+
\sum_{\mathcal B} b_\omega b_{\omega'} k_{e'})$.
The top loss is $\gamma+4\rho$ and the expected tail loss is at
least $\gamma-4+4\|c\|^2+\mathbb E\Delta_\omega'$ by \eqref{recttail}.
With $m=\|b-rc\|_2$, the polarized loss is therefore at least
\begin{equation}\label{match}
 \gamma-(4-\gamma)r^2+4m^2+r^2\mathbb E\Delta_\omega'
 -8r\sum_{\mathcal B} b_\omega b_{\omega'} k_{e'}.
\end{equation}
For each bad--bad pair, the two matched good assignments differ by
flipping the endpoints of the cell opposite the original flip. Indeed
the two sole satisfied cells are opposite, so their matching flips
together toggle all four signs. The new flip cell is adjacent to the
unique unsatisfied cell of the first good assignment. Of the two
intermediate assignments obtained by a single endpoint flip, one is
bad. The product of their probabilities equals that of the matched
good assignments by independence. Hence $|c_\omega c_{\omega'}|\le\sqrt\rho$.
Using $b_\omega\le r |c_\omega|+m$ and $\sqrt\rho\le m+r$ gives
$b_\omega b_{\omega'}\le m^2+2rm+r^2(m+r)$.
With $r\le1/64$ the subtracted term of \eqref{match} is at most
$m^2+129r^2m+64r^4$. Completing the square proves the bound, retaining
the nonnegative slack term.
\end{proof}
\subsection{A partially filled last entry}\label{sec:sharp}
\begin{lemma}\label{lem:odd}
For all sufficiently small $r\ge0$, uniformly in odd $m\ge3$ and
$0\le z\le1$, the minimum loss on $(1,r,\ldots,r,zr)$ of length $m$
is $D_*(1,r)+\gamma z^2r^2$.
\end{lemma}
\begin{proof}
Consecutive pairs attain this bound. Rank three follows from
Section~\ref{sec:rank}. For $m\ge5$ remove a common scalar line
of maximizing Alice reflections. The residual list by interlacing
has the form $(y,r,\ldots,r,ur)$, with $r\le y\le1$, $z\le u\le1$.
For $y/r$ sufficiently large apply Lemma~\ref{lem:point} after
rescaling by $y$. The residual $W=(1-u)^2$ and $\mu=2u(1-u)$.
Adding the scalar loss of at least
$\gamma(1-y^2+(1+z^2-u^2)r^2)$ gives at least
\[
 D_*(1,r)+\gamma z^2r^2+
 2(1-u)r^2\big(\gamma-1508u r^2/y^2\big)
\]
by monotonicity of the qubit advantage.

Suppose therefore there are violations with $r\to0$ and $y=O(r)$.
The removed unit direction has squared first coordinate $1-O(r^2)$
by its mass. Write it proportional to $e_1+r w$ with bounded $w$
on the tail. Orient both of its signs to $+1$ by flipping Alice signs
and applying the induced signed permutation on Bob. Let $A_i$ now
denote Alice's original tail compressions and $a_i$ her top entries.
Her columns below the first entry are exactly
$\alpha_i=r(I-A_i)w$, and $a_i=1-O(r^2)$.

Let $P,Q$ be the last two tail prefixes. Both endpoint lists
$z=0,1$ satisfy the bound. Since the asserted answer has cross value
$D_*(1,r)$ in their quadratic interpolation, the same observables
must have polarized loss strictly below $D_*(1,r)$.
Thus \eqref{match} implies $\mathbb E\Delta_\omega'=O(r^2)$.
Moreover we need a gain of $(4-\gamma)r^2+O(r^4)$ over the classical
top and the ordinary tail bound $\beta j r^2$.
Writing Bob's top entries as $1-f,b$, the top pays at least
$(a_0+a_1)f$ from two, since the other deductions are
$(1-a_i)(1+(-1)^i b)$. The two cross terms are
$O(r^2\sqrt f)$ and $O(r^2\sqrt{1-b^2})$ by the column estimates.
Hence $f=O(r^2)$ and $b$ stays away from both endpoints.

The all-positive draw has probability bounded below. Hence \eqref{recttail} is tight up to $o(1)$. For the drawn reflections, $s\to1$ and
$e=Pu/s=u+o(1)$. The $H$ row is negligible. Hence
\[
 \operatorname{Re}\langle Q(A_0-U)e,Q(B_0+B_1)e\rangle\to4 .
\]
This forces $A_0u=-u+o(1)$ by the first norm, then $B_lu=-u+o(1)$
for both $l$ by substitution. The first slack in the estimate with $L$
also tends to zero. Since $Tu=u+o(1)$ this gives
$|\langle u,v\rangle|\to1$. In particular $Tv=v+o(1)$.
Both drawn Alice reflections act as minus the identity on $v$ up to
$o(1)$, and differ from the original compressions by $O(r^2)$.
Thus by the column formula the second cross term has magnitude at most
\[
 2r^2\sqrt{1-b^2}\,\|w\|\,\|(A_0-A_1)Tv\|=o(r^2),\qquad\text{a contradiction.}\qedhere
\]
\end{proof}
\section{The exact boundary at large rank}\label{sec:exact}

Write $n=R-1$, $w=\mathbf1_{\{R\ {\rm odd}\}}$,
$h=4/\gamma-1=1+2\sqrt2$. For $p\in[1/3,1]$ and large $R$ choose
$x_R,t_R\ge0$ by
\begin{equation}\label{construction}
 x_R^2+nt_R^2=1,\qquad
 D_*(x_R,t_R)+\gamma w t_R^2=\gamma p,\qquad x_R^2\ge1/4 .
\end{equation}
This is a single scalar equation. Put $Q_R=(x_R-t_R)^2+w t_R^2$.

\begin{theorem}\label{th:exact}
For all sufficiently large integers $R$, simultaneously for
$1/3\le p\le1$,
\[
 2(1-F_R(p))=
 \begin{cases}
 \max\{1/3,Q_R\},& R\ \text{odd},\\
 \max\{1/3,Q_R,Q_{R-1}\},& R\ \text{even}.
 \end{cases}
\]
On any compact subinterval of $(1/3,1)$, for all sufficiently large
$R$, every minimizing list has exactly the amplitudes
$x_R,t_R,\ldots,t_R$. In particular the rank cap binds. For each $R\ge2$ the same full-rank
formula $2(1-F_R)=Q_R$ holds sufficiently close to $p=1$, using the
solution near $(1,0)$.
\end{theorem}

The lower bound on $2(1-F_R)$ is constructive. Use $\Phi_3$, or use
the first pair in \eqref{pair}, followed by ideal Bell blocks and,
if necessary, a classical line. For the reverse direction it will
be useful to invert the curves.

\subsection{The least loss at a prescribed fidelity}
For $0\le r\le1$ let $X_r(t)$ be the solution near $p$ in the variable
$a$ of $D_*(\sqrt a,t)/\gamma+r t^2=p$. Define
$f_r(t)=(\sqrt{X_r(t)}-t)^2+r t^2$. Uniformly for small $t$,
\begin{align}
 X_r(t)&=p+(h-r)t^2+O(t^4),&
 \partial_r X_r(t)&=-t^2+O(t^6),\label{implicit}\\
 \partial_t f_r(t)&=-2\sqrt p+O(t),&
 \partial_r f_r(t)&=t^3/\sqrt p+O(t^4).\label{implicit2}
\end{align}
Indeed expansion of the square root gives
$D_*(\sqrt a,t)/\gamma=a-h t^2+8t^4/(\gamma a)+O(t^6)$
with analytic remainder for $a$ bounded away from zero. In particular
$X_r$ has bounded derivative in $t^2$. Thus $X_w(t)+nt^2=1$ gives
the unique solution in \eqref{construction} for large $n$, with
$U=t_R=\sqrt{(1-p)/(n+O(1))}$ and $Q_R=f_w(U)$.

We first fix $1/3<q<1$ and minimize normalized loss $\ell/\gamma$.
Write the list up to normalization as $1\oplus rD$ as in
Lemma~\ref{lem:point}, padding to length $R$. Put
\[
 \lambda=n-\Tr D^2,\quad Z=1+(n-\lambda)r^2,\quad
 P=(1-r)^2+Wr^2,\quad H=D_*(1,r)/\gamma-(1-r)^2.
\]
Then $q=P/Z$. In particular with $u=1-q$ we have
\begin{equation}\label{root}
 u=2r+[q(n-\lambda)-1-W]r^2 .
\end{equation}
At full flat rank $R$ use $\lambda=0,W=w$ and the smaller nonnegative
root. This trial has normalized loss $q+qH/P$ and $r$ uniformly small
as $R\to\infty$. Any minimizer therefore also has small $r$, by
\eqref{retained}, since $x>1/\sqrt6$. At fixed $R$ the same holds
as $q\to1$ since $q\le x^2$. Rank two follows directly from
\eqref{pair}. In what follows $R\ge3$.

Put $\eta=\lambda-|W-w|\ge0$. Indeed, for even $R$,
$W\le(1-d_n)^2$, and for odd $R$, $W\ge d_n^2$. We claim
\begin{equation}\label{energy}
 \ell/\gamma-q\ge J(\lambda,W)-C\min(1,\eta)r^4,\qquad
 J(\lambda,W)=qH/P ,
\end{equation}
with an absolute constant $C$, for the normalized list.
For even $R$ this follows from Lemma~\ref{lem:point} since
$\mu\le1-d_n^2-W$. For odd $R$ combine the last two prefixes
\emph{before} applying the unequal-prefix bound. By Lemma~\ref{lem:odd}
their whole contribution has the exact lower bound
$d_{n-1}^2D_*(1,r)+\gamma d_n^2r^2$ before normalization, by homogeneity.
If $d_{n-1}=0$ the contribution vanishes. The remaining unequal terms
have total weight at most $2(1-d_{n-1})\le2\eta$, as required.

\subsection{Eliminating the extra parameters}
At fixed $q,W$ decrease $\lambda$ to $|W-w|$ in \eqref{root}.
The comparison is scalar, so intermediate parameters need not be
realizable. Along the small root
\[
 r_\lambda=qr^3/[2(u-r)],\qquad
 H=2r-(4/\gamma)r^2+O(r^4),\qquad J_r=2q+O(r).
\]
Here $u-r\ge r(1-2r)$. If the new root is at least half the old,
the decrease in $J$ is at least a constant times $\eta r^3$.
Otherwise it is at least a constant times $r$. Both strictly absorb
the error in \eqref{energy} for $\eta>0$ and small $r$.

On the boundary $\lambda=s$, $0\le s\le1$, put $W=1-s$ for odd $R$
and $W=s$ for even $R$. All small roots stay uniformly small in the
regimes under consideration by \eqref{root}. Define
$E=P r H'/H-rP_r$ with partial derivative at fixed $W$. Then
\[
 E=1-(2/\gamma)r+O(r^2),\qquad E_W=-r^2+O(r^3).
\]
Differentiating \eqref{root} gives
\[
 \frac{d}{ds}\log J=\frac{r^2}{2P(u-r)}
 \begin{cases}
 2(u-r)-uE,&R\ \text{odd},\\
 (1+q)E-2(u-r),&R\ \text{even}.
 \end{cases}
\]
For odd $R$, $u-2r\ge-2ur^2$ since $n\ge2$. Thus the bracket is
positive. For even $R$, $r'>0$ and the derivative of the bracket is
$[(1+q)E_r+2]r'+(1+q)E_W<0$, since $E_r=-2/\gamma+O(r)$.
The estimates follow by analytic expansion, uniformly in $W$.
There can be no interior minimum. If $q\ge1/2$ the even bracket is
positive as well.

Thus only $s=0$, or $s=1$ for even $R$, can win. These choices require
respectively a flat tail or a flat tail with a final zero, by the
constraints defining $\eta$ and $W$. Both are attained with the
claimed loss. On either flat curve $q$ strictly decreases with small
$r$ by $q=P/Z$ and the normalized loss decreases too, since
\[
 1-\ell/\gamma=
 \frac{(n+h-w+O(r^2))r^2}{1+nr^2}
\]
has positive derivative there for bounded $nr^2$. Use the corresponding
$n,w$ for each curve. Inverting and including $q=1/3$ via $\Phi_3$
proves the formula. The endpoint $q=1$ is immediate. The comparison
below proves the asserted full-rank conclusion in the interior.
\hfill$\square$
\subsection{When an extra dimension is useful}\label{sec:switch}

The option of using $R-1$ in Theorem~\ref{th:exact} is necessary.
For every sufficiently large even $R$, the end of the plateau is
exactly the same as for $R-1$. Immediately beyond that point the two
boundaries still agree. There is then a single crossing after which
rank $R$ improves strictly, up to the product endpoint.

To see this, prescribe the desired value $q\ge1/3$ rather than $p$.
Put $c=1-q$ and let $t,u$ be the small nonnegative solutions
\[
 Rt^2+2t\sqrt q=c,\qquad
 (R-2)u^2+2u\sqrt{q-u^2}=c .
\]
These are the even and preceding odd constructions. Their leading
amplitudes are $t+\sqrt q$ and $u+\sqrt{q-u^2}$ respectively.
Write $p_{\rm e},p_{\rm o}$ for the normalized losses. They increase
strictly with $q$ for large $R$. Indeed for a fixed rank the quantity
$q$ decreases with the tail height, and so does $p$, by normalization
and the derivative in \eqref{implicit}. At a given $q$ the smaller
loss wins.

Writing $\sigma=1+h$, the exact loss as a function of tail height $v$
and parity $w$ satisfies
\[
 p=q+2v\sqrt q+(2-\sigma)v^2-wv^3/\sqrt q+
       8v^4/(\gamma q)+O(v^5).
\]
For $q$ in a compact subinterval of $[1/3,1)$, subtraction of the
normalizations gives
\[
 u-t=\frac{t^3}{c}+
 \left(\frac1{2\sqrt q\,c}+\frac{\sqrt q}{c^2}\right)t^4+O(t^5).
\]
Consequently
\begin{equation}\label{switch}
 \frac{p_{\rm o}-p_{\rm e}}{t^3}
 =\frac{3q-1}{\sqrt q\,c}
 +\left(\frac{3-2h}{c}+\frac{2q}{c^2}\right)t+O(t^2).
\end{equation}
These expansions can be differentiated in $q$ there, by analyticity
in $q,R^{-1/2}$ after scaling $t,u$ by $\sqrt R$.
At $q=1/3$ the coefficient of $t$ is $(4-2h)/c<0$.
The first term has strictly positive derivative near $1/3$.
Thus the sign changes once near $1/3$ and stays positive on compact
intervals farther to the right. In particular this proves the
full-rank assertion on compact subintervals. The crossing is at
\[
 q_c=\frac13+\frac{2h-4}{9}\sqrt{2/R}+O(R^{-1}).
\]

For completeness, on $2/3\le q<1$ the mean value theorem gives
$u/t=1+O(1/R)$ and
\[
 u-t=\frac{t^2}{Rt+\sqrt q}\,(1+O(t+1/R)).
\]
Indeed the discrepancy in normalization at $t$ is $2t^2+O(t^3)$,
and the derivative is comparable to $Rt+1$ between the two roots.
The positive contribution $2\sqrt q(u-t)$ dominates $u^3/\sqrt q$:
the ratio of the latter to the former is
$(Rt^2+\sqrt q\,t)(1+o(1))/(2q)\le1/4+o(1)$.
All remaining terms in the difference are $o(u-t)$ uniformly.
This proves the asserted crossing. For odd rank the preceding even
rank cannot tie above the plateau away from $p=1$, by the full-rank
conclusion in the proof of Theorem~\ref{th:exact} for odd $R$.

\subsection{Expansions and the two endpoints}
For $1/3\le p\le p_0<1$ put $T=\sqrt{(1-p)/n}$. Substituting
$t_R=T(1-(h-w)/(2n)+O(n^{-2}))$ in \eqref{construction} gives
\begin{equation}\label{full}
 Q_R=p-2\sqrt p\,T+(1+h)T^2+
 \frac{(2p-1)(h-w)}{\sqrt p(1-p)}T^3+O_{p_0}(n^{-2}).
\end{equation}
At even rank the competing $Q_{R-1}$ changes the maximum with $1/3$
by at most $O(n^{-2})$, by \eqref{switch} and the bounded derivatives
of the inverse losses there. The cubic parity coefficient vanishes
at $p=1/2$. The end of the plateau is obtained from the odd construction
at $q=1/3$. Expanding in the rank cap gives
\[
 p_R=\frac13+\frac{2\sqrt2}{3\sqrt R}
       -\frac{2h}{3R}+\frac{\sqrt2(4h-3-2w)}{6R^{3/2}}+O(R^{-2}).
\]
At $p_R$ both $\Phi_3$ and a list with one large amplitude and a
flat tail minimize fidelity. Their entropies are respectively $\log3$
and $(2/3+o(1))\log R$.

Near the classical endpoint, $2/3\le p\le1$, the relevant construction
for large $R$ uses all $R$ entries for $p<1$. Write
$N=n+h-w$, $\tau=\sqrt{(1-p)/N}$. Then $t_R=\tau+O(\tau^3/N)$ and
\[
 F_R=1-p/2+\tau\sqrt{p+(h-w)\tau^2}-(1+h)\tau^2/2+
 O(\tau^4+\tau^3/N).
\]
In particular $O((1-p)/R)$ alone cannot bound the error after
$1-p/2+\sqrt{p(1-p)/R}$ uniformly. Take even $R$ and prescribe
$t_R=R^{-3}$ in \eqref{construction}. Then $1-p\sim R^{-5}$.
The latter approximation exceeds the constructed fidelity by
$(\sqrt2+o(1))R^{-4}$, whereas $(1-p)/R\sim R^{-6}$.
\section{The cost of nearly worst fidelity}\label{sec:entropy}
Fix $1/3<p<1$ and impose both score at least $\beta-\gamma p$ and
fidelity at most $1-p/2+\delta$. Write $R_{\min}$ for the least
feasible rank and $H_{\min}$ for the infimum of the entropy
$-\sum s_i^2\log s_i^2$, using natural logarithms and $0\log0=0$.
The feasible class consists of finite pure strategies with no common
rank bound.

\begin{corollary}\label{cor:cost}
For CHSH, as $\delta\downarrow0$, with $k=2/\gamma=1+\sqrt2$,
\begin{align*}
 R_{\min}&=\frac{p(1-p)}{\delta^2}-\frac{2k(1-p)}{\delta}+O_p(1),\\
 H_{\min}&=2(1-p)\log(1/\delta)+(1-2p)\log p\\
 &\quad-\frac{2k(1-p)}p\delta
 -\frac{2h}p\delta^2\log(1/\delta)+O_p(\delta^2).
\end{align*}
\end{corollary}
\begin{proof}
For small $\delta$, $q\ge p-2\delta>1/3$, so $t=O(\delta)$.
Write the list as $x(1\oplus(t/x)D)$ with $W$ as in
Lemma~\ref{lem:point}. Rescaling gives $x^2\le p+(h-W)t^2+O_p(t^4)$ even
when the rank grows arbitrarily quickly. Thus
$q\le p-2\sqrt p\,t+(1+h)t^2+O_p(t^3)$. Inverting gives
\[
 t\le t_*+O_p(\delta^3),\quad t_*=\delta/\sqrt p+k\delta^2/p^{3/2},
 \qquad x^2\le a_*+O_p(\delta^3),\quad a_*=p+h\delta^2/p.
\]
Hence $R\ge1+(1-x^2)/t^2$ gives the rank lower bound.
For entropy, every tail probability is at most $t^2$, so
\[
 H\ge -x^2\log x^2-(1-x^2)\log t^2.
\]
The right side decreases in both $x^2$ and $t^2$ here. Inserting the
upper bounds gives the claimed expansion. In particular the logarithmic
correction comes from the change in tail mass.

For simultaneous matching take the construction \eqref{construction}
at even $R$ equal to $p(1-p)/\delta^2-2k(1-p)/\delta$ rounded up to
even and increased by a sufficiently large fixed even integer.
Indeed the first two correction terms in \eqref{full}
then give $\delta+O_p(\delta^3)$ before the fixed increase. Each unit
increase reduces their sum by $(1+o(1))\delta^3/(2p(1-p))$ and the
remainder is bounded by a fixed multiple of $\delta^3$. Thus fidelity
is admissible. Here $t=t_*+O_p(\delta^3)$,
$x^2=a_*+O_p(\delta^3)$ and the entropy inequality is equality.
\end{proof}

There is also an exact rounding rule for all sufficiently small
$\delta$ at fixed $p$. For $w=0,1$ solve
$f_w(v_w)=p-2\delta$ near zero and round
\[
 1+(1-X_w(v_w))/v_w^2
\]
up to the next integer of parity $w$, retaining an exact integer
of the required parity. Take the smaller of the two answers. Indeed
the real rank in this display decreases with the tail height near zero.
Theorem~\ref{th:exact} accounts for both parities, and
Theorem~\ref{th:rank} rules out bounded ranks as $\delta$ tends to zero.

\subsection{The oscillation in the next entropy term}
The error at order $\delta^2$ hides a discrete effect. Put
$v=v_0$ from the rounding rule, $A_0=X_0(v)$, $y_0=v^2$,
$B(A,y)=-A\log A-(1-A)\log y$. Write $\phi(u)=-\{u\}\log\{u\}$
for the continuous periodic function defined using fractional part,
with value zero at integers. Then
\begin{equation}\label{osc}
 H_{\min}=B(A_0,y_0)+2y_0\phi\left(\frac{1-A_0-y_0}{2y_0}\right)
                  +o_p(\delta^2).
\end{equation}
In particular the lower and upper limits of
$(H_{\min}-B(A_0,y_0))/\delta^2$ are $0$ and $2/(\mathrm e p)$.
Indeed the real pair count tends continuously to infinity. For the
upper bound take the leading optimal pair of probabilities $A_0,y_0$,
then equal pairs filled up to $y_0$ and one equal pair absorbing
any remainder. Both constraints hold with equality.

For the lower bound write $A=x^2,y=t^2$. The point bound gives
$A\le X_W(t)+O_p(t^4)$ and $q\le f_W(t)+O_p(t^4)$.
Since $t=O_p(v)$, \eqref{implicit}--\eqref{implicit2} give
\[
 t\le v+O_p(Wv^3+v^4),\qquad A\le A_0-Wv^2+O_p(v^4).
\]
In the second inequality use $h-W>0$. Take competitors within
$o(v^2)$ of the infimum. Since $H\ge B(A,y)$, the witness implies
$A_0-A=O_p(v^2/\log(1/v))$. Indeed increasing $y$ to its upper cap
costs at most $O_p(v^2)$ relative to $y_0$, and the magnitude of
the $A$ derivative there is of order $\log(1/v)$.
Thus $W=o(1)$, $A=A_0+o_p(v^2)$ and $y\le Y=y_0+o_p(v^4)$
for a suitable upper bound $Y$.

Replace consecutive probabilities from index three onward by their
pair means, padding with zero. The entropy increase is at most
$2Wy=o_p(v^2)$ since $\log z\le z-1$ bounds the increase on a pair
$a,b$ by $(a-b)^2/(a+b)\le2(\sqrt a-\sqrt b)^2$.
Fill the second probability to $Y$ from the smallest pairs equally,
then fill the remaining pairs greedily to the same cap. Each transfer
from smaller to larger decreases entropy by concavity. Hence
\[
 H\ge B(A,Y)+2Y\phi((1-A-Y)/(2Y))-o_p(v^2).
\]
The first term is at least $B(A_0,y_0)-o_p(v^2)$ by the one-sided
bound $A-A_0\le O_p(v^4)$. The argument of $\phi$ changes by $o_p(1)$,
proving \eqref{osc} by uniform continuity.

\subsection{Other costs and stability}
For any game satisfying \eqref{profile} with strict advantage, the first
rank equivalent and the entropy expansion through the constant term
hold by \eqref{retained} and \eqref{flat}. Indeed $t\le\delta/\sqrt p+O_K(\delta^2)$
at fixed $p$, $x^2\le p+O_K(\delta^2)$, and a multiple of the optimal
size within bounded distance above $p(1-p)/\delta^2$ suffices.
For fixed R\'enyi order $\alpha>0$, $\alpha\ne1$, the corresponding
CHSH entropy infimum is
\[
 \frac{\log(a_*^\alpha+(1-a_*)t_*^{2\alpha-2})}{1-\alpha}
 +\begin{cases}
 O_{p,\alpha}(\delta^2),&\alpha<1,\\
 O_{p,\alpha}(\delta^3+\delta^{2\alpha}),&\alpha>1.
 \end{cases}
\]
Indeed on the tail compare each probability to the power $\alpha-1$
with $t^{2\alpha-2}$. After the logarithm and division, both upper
bounds again minimize the resulting expression for small $\delta$.
The errors follow by differentiation and the flat-tail construction.
In particular the infimum of the min-entropy is $-\log p-h\delta^2/p^2+
O_p(\delta^3)$ by the bound on the largest probability.

There is also a stability conclusion. If a sequence uses rank
$R\sim p(1-p)/\delta^2$, then $Rt^2\to1-p$ and $x^2\to p$.
Consequently the sum of absolute differences of the tail probabilities
from $(1-p)/(R-1)$ tends to zero, by first comparing them to their
common upper bound $t^2$. For entropy alone, equality up to $o(1)$
forces $\sum_{i\ge2}s_i^2\log(t^2/s_i^2)=o(1)$ by the entropy proof,
omitting zero terms. Thus almost all tail mass is near the largest tail
probability in relative terms. This does not bound the number of
arbitrarily small additional entries.
\section{What the prescribed scores miss}\label{sec:examples}
It is possible to keep even the \emph{optimizers} on every $\Phi_m$
and still change the guarantee for an unknown pure state.

\begin{theorem}\label{th:pair}
Put $u=(4,4,4,5)^T$ and $K=\operatorname{diag}(\lambda)-uu^T$.
Consider the two games
\[
 \begin{array}{c|rrrr|ccc}
 &\multicolumn{4}{c|}{\lambda}&\beta&C&Z\\ \hline
 U&496&496&37&52&1081&1080&1224\\
 V&448&448&79&106&1081&1080&1224
 \end{array}
\]
Their maximizing measurement pairs on the supports of every prescribed
$\Phi_m$ coincide. Their optimal raw scores and winning probabilities
agree in every dimension, with
\[
 m\Delta_m=\min(1,49/m)\quad(m\ {\rm odd}),\qquad
 \Delta_m=0\quad(m\ {\rm even}).
\]
For every $e\ge0$, $2W_2^V(e)=T_2(e)$. At raw loss budget $1/51$
(win probability at least $58777/62424$), the infimum of optimal
squared Bell fidelity for $U$ lies at least $1/689163$ below that for
$V$. The curves differ at arbitrarily small positive losses.
\end{theorem}

Here $W_2$ has its usual supremum convention, so the infimum of fidelity
is $1-W_2$. These matrices have the same
signs and different question distributions. We give a second construction
with a common uniform distribution in Section~\ref{sec:uniform}.

\subsection{Why four questions?}
A positive odd profile decaying faster than $1/m$ requires at least
four questions on each side.
\begin{proposition}\label{pr:three}
If Alice has three questions and $\beta>C$, some pair $i,j$ satisfies
\[
 \inf_{m\ {\rm odd}}m\Delta_m\ \ge\
 \beta-\max_{\pm}\beta(u_i=\pm u_j)>0 ,
\]
where the constrained maxima use unit vectors in the vector program.
\end{proposition}
\begin{proof}
After optimizing Bob, maximize $\sum_y\sqrt{k_y^T G k_y}$ over
three by three correlation matrices $G$, with $k_y$ the columns of
$K$. Strict concavity of the square root fixes each radicand throughout
the maximizing set. The normals in the three free coordinates are
proportional to $(k_1k_2,k_1k_3,k_2k_3)$ for $k=k_y$.
If their span has dimension at least two, the set is a point or
segment. At each endpoint at most one pair has absolute correlation
one, since two would yield a sign optimum. A third pair therefore
stays uniformly away from collinearity. If the span is a coordinate
line, its one fixed correlation must be interior for the same reason.
In the remaining cases either all columns have support at most one,
or all columns of support greater than one have full support and are
proportional, by dividing the pair products. Both allow a sign optimum.

For the selected pair take optimal reflections on odd $\Phi_m$.
On their common eigenline Alice's action vectors are equal up to sign.
Choose a basis starting on this line with the conjugate basis for Bob
to preserve $\Phi_m$. Its first row in the proof of
Lemma~\ref{lem:charge} incurs the displayed loss, and all other rows
incur nonnegative losses.
\end{proof}

\subsection{Four weighted reflections}
More generally let $u$ be a positive polygon list (no entry exceeds
the sum of the others) and take positive $\lambda$ with
$\sum u_a^2/\lambda_a\le1$. Then $K\succeq0$, $\beta=\sum\lambda_a$ and
\begin{equation}\label{polygon}
 m\Delta_m=\min_{Z_a^*=Z_a,\ Z_a^2=I}\left\|\sum_a u_a Z_a\right\|_F^2 .
\end{equation}
Indeed, on real vector lists the bilinear form is bounded by the
average of its two quadratic forms. Copied unit vectors forming a
closed polygon attain the upper bound. On any fixed pure state, absorb
the transpose in Bob's observables and use the same argument with the
real inner product $\Tr X D Y D$ on Hermitian matrices, where $D$ is
the positive Schmidt diagonal. We can start with optimal reflections
and copy the better list. On $\Phi_m$ this gives \eqref{polygon}.
With strict positivity of $K$, equality requires identical lists on
the supports. Every maximizing list consists of reflections since the
quadratic form is strictly convex and a contraction with an interior
eigenvalue can be perturbed in both directions. In Theorem~\ref{th:pair}
the two sums $\sum u_a^2/\lambda_a$ are $58315/59644$ and $14942/29309$.
Thus precisely the same minimizing lists in \eqref{polygon} describe
all optimizers. The score and mass columns follow by summation, with
$C=\beta-\Delta_1$.

\begin{lemma}\label{lem:interval}
Group four weights into two pairs. Their absolute spectral intervals
are $[|p-r|,p+r]$ for each pair $p,r$. Let $\delta$ be the least
distance between an endpoint of one interval and an endpoint of the
other, and $L$ their overlap length. Even deficits vanish. In odd
dimension $m$ the right side of \eqref{polygon} is zero for a shared
endpoint, $\delta^2$ for strict containment, and
$\min(\delta^2,L^2/m)$ for a proper crossing.
\end{lemma}
\begin{proof}
Write the weighted sum as $A-B$, taking the negative of the second
pair for $B$. Each pencil has eigenvalues paired as $s,-s$ in its
absolute interval, with any unpaired eigenvalues at signed endpoints.
Indeed the anticommutator of two reflections commutes with both. On a
block where half the anticommutator is $tI$, the reflections agree
up to sign for $|t|=1$. Otherwise subtract $t$ times the first from
the second and normalize to obtain anticommuting reflections. These
give traceless two-dimensional blocks by pairing the eigenspaces of
the first. Conversely, planar Pauli directions realize every such pair
by triangle geometry, and signs realize the singleton endpoints.
Matching a common pair gives the even assertion. Adding the closest
singleton endpoints gives cost $\delta^2$ in odd dimension.

The squared distance dominates the squared distance of the eigenvalue
lists matched in decreasing order, by trace rearrangement. An exterior
singleton gives cost at least $\delta^2$, settling containment. For a
crossing $[a,A_0],[b,B_0]$ with $a<b<A_0<B_0$, in the remaining
case all singleton magnitudes are $A_0$ and $b$, respectively. On the
matched positions draw the two opposite-pair matchings. Cycles have
even length, so some path has odd size, possibly one vertex. It has
one unmatched endpoint of each kind. Summing the signed differences
on the path cancels all paired values, leaving magnitude at least
$A_0-b=L$. Cauchy--Schwarz gives squared cost at least $L^2/m$.

For attainment put $h=L/m$. Use diagonal pencils with entries
\begin{equation}\label{stagger}
 A_k=(-1)^k\big[A_0-(k+(k\bmod 2))h\big],\qquad B_k=A_k-h,
 \qquad 0\le k<m .
\end{equation}
The first pencil has singleton $A_0$ followed by opposite pairs, the
second has opposite pairs followed by singleton $b$. Thus $A-B=hI$.
\end{proof}

For sorted weights $a\ge b\ge c\ge d$, pairing $(a,b),(c,d)$ gives
$P=b+c+d-a$, $R=a+d-b-c$, $\delta=\min(P,|R|)$ and
$L=\min(P,2d)$. For disjoint endpoint sets the crossing case is
$R>0$. In Theorem~\ref{th:pair} the intervals are $[0,8],[1,9]$.

\subsection{An all-score criterion}
In the crossing case let $d_i=\sqrt{i\Delta_i}=\min(\delta,L/\sqrt i)$
for odd $i$. Suppose $0<\delta\le\min_a u_a$. Define
\[
 J=2+(L/\delta)^2,\qquad
 z=\min_a\frac{\lambda_a}{u_a\delta}(2-\delta/u_a),\qquad
 M(y)=\min_{s\ge0}\{zs+y(1-s)_+^2\}.
\]

\begin{proposition}\label{pr:criterion}
If $M(1)\ge1$ and $M(J)\ge(J+1)/2$, then $2W_2(e)=T_2(e)$ for all
$e\ge0$. For odd $j\ge1$, $n=j+2$ and $\Delta_n\le e\le\Delta_j$,
\[
 T_2(e)=\max\{1/n,e/d_j^2\}.
\]
\end{proposition}
\begin{proof}
The formula for $T_2$ follows by splitting the odd dimensions at $n$.
Both lower bounds follow by dilution as in Theorem~\ref{th:main}.
Loss zero follows there too, and above the classical loss a product
state suffices. Set $q=2V_2=\sum_{i\ {\rm odd}}g_i^2$ and $d=d_j$.
We show $q>1/n\Rightarrow\ell\ge qd^2$.

Copy optimal reflections at this state. At prefix $i$, write $X_a$
for their compressions and put
\[
 H_i=\sum_a\lambda_a\Tr(I-X_a^2),\qquad U_i=\|\sum_a u_a X_a\|_F^2.
\]
Then $Q_{ii}=H_i+U_i$ and $Q_{ik}\ge U_i$ for $k>i$. Indeed, the
additional score from the outgoing blocks is at most $H_i$ by dropping
the negative square. For odd $i$,
\begin{equation}\label{leak}
 \sqrt{U_i}\ge(d_i-H_i/(z\delta))_+ .
\end{equation}
If $H_i\ge z\delta^2$ this is immediate. Otherwise each eigenvalue $x$
of $X_a$ has $|x|>1-\delta/u_a$ by the definition of $z$.
Rounding to spectral signs changes the weighted sum in Frobenius norm
by at most $\sum_{a,x}u_a(1-|x|)\le H_i/(z\delta)$.
Use \eqref{polygon}.

Use only odd indices, with $w_i=g_i/\sqrt q$ and
$\sum w_i^2=1$. Call $i<n$ early, the rest late. Let $a,b$ be the
Euclidean norms of the two sublists. We have
$\sum_{i,k}\min(i,k)w_iw_k\le1/q<n$, so $a>0$. If $b=0$ the early
diagonals suffice. Otherwise set $r=a/b$. The mass bound gives
\[
 \sum_{\rm late}i w_i^2<n-a^2-2ab,\qquad r>2/(n-1).
\]
Since $d_i^2\ge jd^2/i$ for late indices, Cauchy--Schwarz gives late
diagonal cost in $\ell/q$ strictly greater than
\[
 \frac{jd^2 b^4}{n-a^2-2ab}=\frac{jd^2 b^2}{D_*},\qquad
 D_*=n+(n-1)r^2-2r .
\]
Now $1-j/D_*\le r$. For $r\le1$ use $D_*\ge n$ and
$D_*-j-(n-1)r=(r-1)((n-1)r-2)\le0$. For $r>1$ it is immediate.

It suffices to charge $d^2(a^2+ab)$ to early diagonals and their
crosses with late indices. Take early probabilities $p_i=w_i^2/a^2$,
write bars for means under $p$, and put $y=1+2b/a$.
Since $w_i\ge a p_i$ and the late sum is at least $b$, the mass bound
gives $y\bar i<n$. Thus $\bar d\ge d$ and
$\bar d\ge\delta/\sqrt{\bar i}\ge\delta\sqrt{y/n}$ by Jensen.
Using both orientations of the crosses, \eqref{leak} and convexity,
the early charge divided by $a^2$ is at least
\[
 \bar H+y\big(\bar d-\bar H/(z\delta)\big)_+^2
 \ \ge\ \bar d^2 M(y)
\]
by substituting $s=\bar H/(z\delta\bar d)$ and using $\bar d\le\delta$.
For $1\le y\le J$, concavity gives $M(y)\ge(y+1)/2$. For $y>J$,
monotonicity gives $M(y)\ge(J+1)/2$ and
$nd^2\le L^2+2\delta^2=J\delta^2$. Thus in either case the last
bound is at least $d^2(y+1)/2$, as required.
\end{proof}

Here $M(y)=y$ for $2y\le z$, and $M(y)=z-z^2/(4y)$ otherwise.
For game $V$, $J=51$, $z=553/16$, and $M(51)-26=141359/52224$.

\begin{corollary}\label{th:stair}
For $K=7I-uu^T$, $u=(1,1,1,2)^T$, and odd $j\ge1$,
\[
 2W_2(e)=T_2(e)=\max\{1/(j+2),je\},\qquad (j+2)^{-2}\le e\le j^{-2}.
\]
On the plateau $\Phi_{j+2}$ suffices. At $e=j^{-2}$ the unique
attaining list is flat of length $j$. On the open increasing segment
the supremum is unattained.
\end{corollary}
\begin{proof}
Here $\delta=L=1$, $z=21/4$ and $J=3$. In the preceding proof
equality with $q>1/n$ requires $b=0$, hence just one odd gap at $j$
since $d_i^2=1/i$. Also $Q_{jj}=1/j$. Its identical prefix
compressions are reflections by strict convexity in each observable
separately (the diagonal entries of $K$ are positive). Thus they have
no outgoing blocks and $Q_{jk}=Q_{jj}>0$ for $k>j$, excluding later
gaps. An earlier even gap at $i$ would require $Q_{ii}=0$, hence
reducing blocks there too, forcing $Q_{jj}\ge1/(j-i)$. This leaves
only the flat list.
\end{proof}
Consequently $W_2(e)\sim\sqrt e/2$ and $E_2(e)\sim e^{1/4}/\sqrt2$
for this fixed integer game.

\subsection{Changing one Schmidt amplitude}
We complete the proof of Theorem~\ref{th:pair}. At odd rank $n\ge51$
use \eqref{stagger} for $A=4(Z_1+Z_2)$, $B=-4Z_3-5Z_4$, with
$h=7/n$. Increase the amplitude on the $+8$ singleton from $1$ to
$1+t$ and leave all others at one, then divide by
$\sqrt N=\sqrt{n+2t+t^2}$. For $t>0$ these are sorted. With $y=8-h$,
\begin{equation}\label{eq:bump}
 q=\frac{1+t^2}{N},\quad
 \ell=h^2+\frac{t^2}{N}
 \frac{(81-y^2)(y^2-1)}{4y^2}
 \left(\frac{\lambda_3}{16}+\frac{\lambda_4}{25}\right).
\end{equation}
Indeed the only odd gaps are the first and last. For copied
reflections the negative square in $K$ contributes loss $h^2$ since
$A-B=hI$. The diagonal part contributes
$\sum_a\lambda_a\sum_{i<k}(s_i-s_k)^2|(Z_a)_{ik}|^2$.
Only the first $B$ pair contributes. Its two diagonal components on
the first slot, up to the overall sign, are $(y^2-9)/(8y)$ and
$(y^2+9)/(10y)$ by resolving the resultant along its axis. Subtract
their squares from one.

At $e_n=49/[n(n-2)]$ one has $T_2(e_n)=1/n$ since $n-2\ge49$.
For $U$, $n=51$, $t=1/23$, substitution gives
\[
 e_n-\ell=\frac{2921523}{1255938461714}>0,\qquad
 q=\frac{265}{13513}=\frac1{51}+\frac{2}{689163}.
\]
For $V$ the exact infimum of fidelity here is $101/102$.
For $t=11/(5n)$ the coefficient of $t^2/N$ in \eqref{eq:bump}
tends to $(17\cdot63/256)(37/16+52/25)$, which multiplied by
$(11/5)^2$ is less than $98=\lim n^3(e_n-h^2)$.
Thus the witnesses are feasible eventually and
$n^3(q-1/n)\to11/25$. This proves the theorem.

In fact a continuum of guarantees is consistent with the same data.
Interpolate the two diagonal lists linearly. Strict positivity and
the common optimizers persist. For two such lists with
$\lambda'_i\le(1+\epsilon)\lambda_i$, the loss of any copied strategy
increases by at most a factor $1+\epsilon$, by the nonnegative terms
used in \eqref{eq:bump} (the general square is
$\Tr D(\sum u_iZ_i)D(\sum u_iZ_i)$).
Dilute at weight $1/(1+\epsilon)$ with a growing even perfect block.
In the limit $q$ is multiplied by this weight since the added
amplitudes tend uniformly to zero and have only one terminal gap.
Taking suprema and reversing the roles proves continuity at fixed
budget. At $1/51$ the endpoint guarantees differ.

\subsection{Every optimizer has rank 51 at the separation}
At $e=1/51$ for $U$, every worst-fidelity state has amplitudes
proportional to $(1+z,1,\ldots,1)$ of length 51 with
\begin{equation}\label{uRange}
 1/25<z<33/625.
\end{equation}
In fact the difference between the two worst squared fidelities is
strictly between $1/600000$ and $1100/169695819$.

To see this, first sharpen the witness. In \eqref{stagger} let the first
difference be $r=1/9$ and the next fifty $h=(7-r)/50=31/225$.
Use $A$ with singleton 8 followed by the pairs $(-a_l,a_l)$,
and $B$ with pairs $(b_l,-b_l)$ followed by singleton 1, where
$b_l=8-r-2lh$, $a_l=b_l-h$ for $0\le l<25$.
All magnitudes lie in the allowed intervals. For $z=43953/10^6$,
$N=51+2z+z^2$, define
\[
 D(y)=\frac{(81-y^2)(y^2-1)}{4y^2}\left(\frac{37}{16}+\frac{52}{25}\right).
\]
The same calculation as \eqref{eq:bump} gives
$N\ell=(1+z)^2r^2+50h^2+z^2 D(8-r)<N/51$ and
$((1+z^2)/N-1/51)/2>1/600000$.

For the converse Theorem~\ref{th:finite} forces two odd gaps $i<k$
of ratio $z$ since $2W_2>T_2=1/51$. Thus $i<51$.
Copy optimal reflections and put $H=H_i$, $b=\sqrt{U_i}$ as in
\eqref{leak}. Rounding the prefix to signs costs at most
$aH$ in resultant norm, $a=4/37$, so $b\ge(1-aH)_+$.
The strict mass inequality and the score constraint give
\[
 k<51+(51-i)z^2-2iz,\qquad
 P=z^2(Q_{ii}-1)+2zQ_{ik}<1-k\Delta_k .
\]
Minimizing $z^2(H-1)+(z^2+2z)(1-aH)_+^2$ over $H\ge0$
bounds $P$ below by $2z$ for $z\ge16/29$ and by $(29/8)z^2$
otherwise. Indeed the interior minimum divided by $z^2$ is
$1/a-1-z/(4a^2(z+2))$. Thus $k\ge51$ and $z<16/29$.
If $k\ge53$, then $z^2>2/50$ and
$1-49/k<2/51+z^2<(29/8)z^2$, impossible. Hence $k=51$,
$z<0.105$ and $z>2i/(51-i)$, forcing $i=1$.

For $0\le b\le1$ minimize the concave $H$ on the box of scalar
compressions sliced by fixed signed resultant. At a vertex at most
one coordinate is fractional. Rounding it to a nearest sign must
give absolute resultant at least one, hence
\[
 H\ge\min_l\lambda_l\left[2(1-b)/u_l-(1-b)^2/u_l^2\right]
 =37(7-6b-b^2)/16.
\]
The minimum follows by checking both endpoints after dividing by $1-b$.
For $b>1$ already $P\ge2z$. Feasibility requires
$P+(50z^2-2z)/51\le2/51$, with left side increasing in $z>1/25$
at fixed measurements. At $z=33/625$ substitute the bound for $H$
into $z^2(H-1)+(z^2+2z)b^2$ and minimize over real $b$.
The excess over $2/51$, including the mass correction, is at least
$45324857/384631640625$. This proves \eqref{uRange}.
The function $(1+z^2)/(51+2z+z^2)$ increases here, yielding the
upper fidelity difference. We do not identify the maximizing $z$.

For comparison, the common sign matrix is $2I-\mathbf 1\mathbf 1^T$.
Uniform signs of product $+1$ on Alice's side, multiplied by half this
matrix for Bob, attain $c=1/2$ in Proposition~\ref{pr:cut}. This is
best possible by its operator norm two. The second general bound gives
rank below 3523 using $t=1/51$, already much smaller than the first
at normalized loss $1/62424$.

\subsection{How large is the separation?}\label{sec:narrow}
For clarity we record tighter bounds independent of an exact solution
of the four-reflection optimization. In the preceding example,
\[
 0.043966<z<0.043968,\qquad
 1.67303<10^6(F_V^{\rm worst}-F_U^{\rm worst})<1.67396 .
\]
All decimals in the proof are terminating rationals. For any unit
vector $f$ boosted by $z$, let $S=A-B$, $\alpha_i=\langle f,Z_i f\rangle$,
$L=\sum\lambda_i(1-\alpha_i^2)$, $b=\langle f,Sf\rangle$.
Expanding with Schmidt diagonal in a basis starting with $f$ gives
\begin{equation}\label{eq:rotate}
 N\ell=\Tr S^2+2z\|Sf\|^2+z^2(b^2+L),\qquad N=51+2z+z^2 .
\end{equation}

In the preceding nonuniform stagger take $r=0.11138$,
$h=(7-r)/50$ and $y=8-r$. Use $f=(e_0+t e_1)/\sqrt{1+t^2}$
on the first two slots with $t=1/600$. Set $w=t^2/(1+t^2)$,
$v=2t/(1+t^2)$, $a=(y^2-9)/(2y)$, $j=\sqrt{16-a^2}$,
$C=37/16$, $D_0=52/25$. Realize the first $B$ pair with top
diagonals $a,y-a$ and off-diagonals $-j,j$ for $-4Z_3,-5Z_4$.
Since the second slot starts the first $A$ pair,
\begin{align*}
 L={}&992[1-(1-w(1+(y-h)/8))^2]+89\\
 &-C[(1-2w)a-vj]^2-D_0[(1-2w)(y-a)+vj]^2 .
\end{align*}
Here $b=r(1-w)+hw$, $\|Sf\|^2=r^2(1-w)+h^2w$,
$\Tr S^2=r^2+50h^2$. Substitution at $z=0.043966$ gives
$N/51-N\ell>10^{-7}$ (one may enclose $j$ between consecutive
multiples of $10^{-8}$ by squaring). Continuity gives strict improvement.

Conversely test $z=0.043968$. A larger feasible boost also works here
since $N\ell-N/51$ increases for $z>1/25$ by $Q_{11}\ge1$.
By \eqref{eq:rotate}, $\Tr S^2\le N/51-z^2<1$. Thus the odd path in
Lemma~\ref{lem:interval} uses more than 49 slots, hence all 51, with sum $\pm7$.
Write $h=7/51$ afresh, $\Tr S=51\sigma h$ with $\sigma=\pm1$,
$P=I-ff^*$ and $\theta=\|PSf\|$. Trace Cauchy on the complement gives
\begin{align*}
 E&=\|S-\sigma h I\|_F^2\ge(51/50)(b-\sigma h)^2+2\theta^2,\\
 E+z(2+z)b^2+2z\theta^2+z^2L&\le M=(2+2z+z^2)/51 .
\end{align*}
Thus $|b|<0.34$, $\theta<0.144$, $L<21.2$.
Split $L=L_{12}+L_{34}$ by pairs. Put
$\rho=4(2-|\alpha_1|-|\alpha_2|)$ and $\eta=\|PAf\|$.
Then $L_{12}\ge230\rho$ since $|\alpha_i|>0.97$ for $i=1,2$,
and $L_{12}\ge15.5\eta^2$ by Cauchy.

The first two means have equal signs. Otherwise
$|y|=|\langle f,Bf\rangle|\le|b|+\rho<0.44$, so
$L_{34}\ge52(1-(4.44/5)^2)>10.9$. Hence $L_{12}<10.3$,
$E<0.020$, $|b|<0.28$, $\theta<0.10$. This gives $|y|<0.325$
and $\|PBf\|\le\eta+\theta<0.916$, contradicting $B^2\ge I$.

Flip all signs if needed. Then $y=8-b-\rho\in[7.55,8.34]$.
For $a=-4\alpha_3$, $a_0=(y^2-9)/(2y)$, let $r_3,r_4$ be the
lengths of $-4PZ_3 f,-5PZ_4 f$, and $t=\|PBf\|$. We have
$|r_3-r_4|\le t$, $(r_3+r_4)^2\le81-y^2$ by the planar triangle
inequality, and $r_3^2-r_4^2=-2y(a-a_0)$. Thus
$|a-a_0|\le Wt$ where $W=\sqrt{81-y^2}/(2y)$.
Expanding $89-Ca^2-D_0(y-a)^2$ about $a_0$ gives
\[
 L_{34}\ge D(y)-J W t-(C+D_0) W^2 t^2,\qquad
 J=9(C+D_0)/y-(C-D_0)y .
\]
Here $D(y)$ is the function in the preceding subsection.
On this interval $J,W$ decrease, $0<J<3.5$, $0<W<1/3$,
$-20<D'<-16$, $-3<D''<0$ by differentiation.

If $\sigma=-1$, the top eigenvalue of $B$ is at least $y$ and has a
negative partner by the path argument. Since $A\ge-8I$,
$\sqrt E\ge h-b-\rho$. Also $\sqrt E\ge h+b$, giving
$E\ge h^2+2h|b|-2h\rho$. Since $t\le\eta+\theta<1.32$,
$L_{34}\ge D(8)-20|b|-3$. Together with $L_{12}\ge230\rho$
this costs at least $h^2+z^2(D(8)-3)>M$.

For $\sigma=1$ put
$G(b)=(51/50)(b-h)^2+z(2+z)b^2+z^2D(8-b)$.
Use $D(y)\ge D(8-b)+16\rho$ and
$L_{12}+2\theta^2/z^2\ge15.5\eta^2+1000\theta^2\ge15.26t^2$.
Completing the square gives
\[
 G(b)+16z^2\rho\le M+z^2\frac{(JW)^2}{4[15.26-(C+D_0)W^2]}.
\]
The fraction is below $0.024$. At $b_0=0.11138$ we have
$G(b_0)-M>0.00002539$, $|G'(b_0)|<0.00003$. Since $G''>2$,
the tangent plus $(b-b_0)^2$ is a lower bound, forcing
$|b-b_0|<0.005$, $\rho<0.001$. Now $y>7.88$ implies
$J<3.185$, $W<0.276$, and the fraction is below $0.013$.
But $G(b_0)-G'(b_0)^2/4>M+0.013z^2$, a contradiction.
The fidelity bounds follow by evaluating the increasing formula for $q$.

\subsection{How much information is lost?}
The order in this last calculation is sharp even allowing arbitrary
measurements and all Schmidt ranks.
\begin{theorem}\label{th:cubic}
For any fixed finite XOR game with positive odd deficits and
$\Delta_i=C_0/i^2$ for all sufficiently large odd $i$, $C_0>0$,
\[
 0\le 2W_2(e)-T_2(e)=O_K((e/C_0)^{3/2})\qquad(e\downarrow0).
\]
\end{theorem}
\begin{proof}
Write $E=e/C_0$ and take odd $j$ with $(j+2)^{-2}\le E\le j^{-2}$.
Eventually $T_2(e)=\max(1/(j+2),jE)$ since the finitely many exceptions
contribute $O_K(E)$. Dilution gives the lower bound. Consider $q>T_2(e)$
and again use $w_i=g_i/\sqrt q$, $p_i=w_i^2$ on odd indices. With
$f_i=i\Delta_i/C_0$, we have $\sum f_i p_i\le E/q<1/j$.
Combining with the mass bound gives
\[
 \sum_i(i-2j+j^2f_i)p_i+2\sum_{i<k}i w_iw_k<2 .
\]
Exceptional coefficients are bounded below by a positive multiple
of $j^2$, the others equal $(i-j)^2/i$. Thus the exceptional mass
is $O_K(j^{-2})$ and the mass below $j/2$ is $O(j^{-1})$.
Among indices at least $j/2$, the sum of the $w_i$ has square at most
$1+4/j$. The largest summand $w_n$ is therefore $1-O(j^{-1})$
by comparison with the sum of squares. Crosses with $n$ bound the sum
of the other such $w_i$ by $O(j^{-1})$, hence their squared mass by
$O(j^{-2})$. Also $n=j+O(\sqrt j)$.

If $n\le j$, all $i\le j$ have $f_i\ge1/j$ eventually, so
$q\le jE/(1-O(j^{-2}))$. If $n>j$, keeping crosses with $n$ gives
\[
 1/q\ge n-\sum_{i<n}[(n-i)w_i^2-2i w_iw_n]_+ .
\]
For $i\ge j/2$ each term vanishes eventually. At smaller ordinary
indices,
$(n-i)w_i\le(1+O(j^{-1/2}))\sqrt{2i}<2i w_n$ uniformly.
Exceptions cost $O_K(1/j)$ altogether, so
$q\le1/(j+2-O_K(1/j))$. Both bounds give the asserted error.
\end{proof}

Dependence on the game is necessary. For $u=(a,a,a,a+1)^T$,
$\lambda_i=\|u\|^2$, $a$ a positive integer, one has $C_0=(2a-1)^2$.
At $e_n=C_0/[n(n-2)]$ and fixed $a$, the analogous first singleton
has limiting coefficient of $t^2/N$ equal to
\[
 B_a=\|u\|^2\frac{(4a+1)(4a^2-1)}{16a^2}
       \left(a^{-2}+(a+1)^{-2}\right)\sim8a .
\]
This follows from the same two components for a resultant tending
to $2a$ with weights $a,a+1$. Taking $t=c/n$ gives limiting scaled
excess $c^2-2c$ whenever $2<c<\sqrt{2C_0/B_a}$. The upper endpoint
grows as $\sqrt a$.

\subsection{Common question distributions}\label{sec:uniform}
A short way to match the laws is to replace $U,V$ by
$U\otimes |V|/Z$ and $|U|\otimes V/Z$, with entrywise absolute values.
Conditioning on the extra question pair gives a strategy on the
original state, and ignoring it attains the original optimum. This
preserves each game's optimal score at every fixed state. The optimal
lists on $\Phi_m$ need not coincide between these two enlargements,
since they use different coordinates.

One can have both a common \emph{uniform} law and identical optimal
lists on every $\Phi_m$. We give the details since allowing extra
questions could otherwise change the certification problem.

\begin{proposition}\label{pr:uniform}
There are two XOR games with $4\cdot2^{20}$ questions per side, each
question pair equally likely, with the prescribed scores, optimal lists
and separation properties of Theorem~\ref{th:pair} in raw units after
replication of the lists. The common mass is now $8192$ and the
winning threshold at $e=1/51$ is $236461/417792$.
\end{proposition}
\begin{proof}
For $K=U,V$, give each question $N=2^{20}$ labels. In block $i,j$
use coefficients $512 S_{ij}/N^2$, where $S_{ij}$ is a sign matrix
with every row and column mean $K_{ij}/512$. We require that
$512 S_{ij}/N$ on the orthogonal complement of constants have norm
at most $17/4$.

First prove sufficiency. On a fixed pure state use the matrix inner
product above and denote Alice's and transposed Bob's lists by $X,Y$,
their label means by $\bar X,\bar Y$, and their mean squared deviations
for each question by $a_i^2,b_i^2$. The score splits into the original
bilinear score on means and a remainder bounded above by
\[
 \frac{17}{4}\sum_{i,j}a_i b_j
 \le \frac{17}{2}\sum_i(a_i^2+b_i^2).
\]
This follows coordinatewise from the block norm and Cauchy--Schwarz.
Bound the first term by the average of the two copied scores on
means. Choosing a uniform representative label independently per
question and copying it increases Alice's mean quadratic score in
expectation by $\sum K_{ii}a_i^2$, and similarly for Bob. Each
resulting list is legal. Since $\min K_{ii}\ge21>17$, the original
statewise optimum dominates, strictly for any nonzero deviation.
Constant replication attains it. Thus every optimizer on the supports
is a replication, proving the claim once the blocks are constructed.

Label the questions by the additive group of
$\mathbb F_{1024}^2$. For $k=K_{ij}$ let $f$ on the field be $+1$
on the first $512+k$ elements in binary order in a fixed binary basis
and $-1$ elsewhere. Use the matrix whose entry at label difference
$(x,y)$ is
\[
 s(x,y)=\begin{cases} f(xy)& x\ne0,\\ f(y)&x=0.\end{cases}
\]
Each fixed $x$ gives the required average over $y$. Additive characters
diagonalize this difference matrix, with normalized eigenvalues the
Fourier coefficients of $s$ under uniform measure.

The sum of the absolute nonconstant coefficients of $f$ is at most
$15/2$. Indeed for a binary initial segment of fraction $p$, splitting
on the first bit contributes $2\min(p,1-p)$ from that bit and leaves
the same sum for the fraction $2p\bmod1$ on one fewer bit. One half
is constant, so each remaining coefficient appears twice at half size.
Two successive contributions total at most $3/2$. There are ten bits.

For a nontrivial additive character $\chi$, each coefficient of
$\chi(xy)$ has modulus $1/1024$, since summing first over $y$ leaves
exactly one $x$. Expanding $f$ gives a bound $(15/2)/1024$ for each
nonconstant coefficient before replacing the zero row. This replacement
adds at most $1/1024$ when the $y$ frequency is nontrivial. At trivial
$y$ frequency and nontrivial $x$ frequency the final coefficient
vanishes by the common mean. Multiplication by $512$ gives $17/4$.
\end{proof}

The same construction converts \emph{any} rational positive
semidefinite game matrix with positive diagonal to a uniform game
preserving the raw optimum on every fixed pure state and precisely
replicating its optimal lists on the supports. Indeed choose a common
rational scale $B$ so the entries divided by $B$ are dyadic in
$[-1,1]$ (clear denominators and then divide by a power of two).
For field size $2^r$ large enough to realize all the sign fractions,
the residual norm is at most $B(r+1)/2^r$ by the same bit recursion.
Choose $r$ so this bound times the number of original questions is
less than the least diagonal entry. The preceding comparison applies.
The total coefficient mass can change.

\clearpage
\section{An arithmetic obstruction}\label{sec:arithmetic}
For a positive polygon list of length $n$, return to
$K=c(I-uu^T/\|u\|^2)$, $c>0$. Here $\beta=cn$ and \eqref{polygon}
applies with its right side multiplied by $c/\|u\|^2$ by rescaling.

\subsection{A finite-size realization of the trace obstruction}
\begin{theorem}\label{th:five}
Let $n\ge5$, $19/20\le u_i\le1$ and $c=1$. Write
\[
 A_M=\min\{|u\cdot z|: z_i\ \text{odd integers},\ |z_i|\le M\}.
\]
For each odd $m\ge7$,
\begin{equation}\label{arithmetic}
 \frac{A_m^2}{m^2\|u\|^2}\le\Delta_m\le
 \frac{A_{\lfloor 17m/100\rfloor}^2}{m^2\|u\|^2}.
\end{equation}
The left inequality holds also below seven. At zero loss a Bell pair is
exactly extractable from every optimal pure strategy if and only if
there is no all-odd integer relation. At $n=5$ some fixed games with
$E_2(0)=0$ have no positive power bound for $E_2(e)$ as $e\downarrow0$.
\end{theorem}
\begin{proof}
The lower estimate is trace Cauchy--Schwarz. For the upper estimate
prescribe any odd traces $|z_i|\le 17m/100$. Take $r_i=(m+z_i)/2$,
$R_i=m-r_i$, $\rho_i=R_i/m=1/2+\eta_i$, so $|\eta_i|\le17/200$.
We need projections $P_i$ of ranks $r_i$ with
$\sum u_iP_i=\lambda I$, $\lambda=\sum u_i r_i/m$.
Then $\sum u_i(2P_i-I)=(u\cdot z)I/m$.

Apply the tight fusion frame criterion \cite[Theorem 3.2.2]{MRS}
with squared weights $u_i/(m\lambda)$. For each $1\le k<m$
and Littlewood--Richardson tuple $(J_0,\ldots,J_n)$ of $k$-subsets
of $\{1,\ldots,m\}$ one must verify
$\sum_i u_i|J_i\cap\{1,\ldots,r_i\}|\ge k\lambda$.
For $J=\{j_1<\cdots<j_k\}$ put $b(J)=\sum_a(j_a-a)$.
Homogeneity of the Littlewood--Richardson rule gives
$\sum_{i=1}^n b(J_i)=b(J_0)\le k(m-k)$. Let $t_i$ count the indices
of $J_i$ greater than $r_i$. Each of its last $t_i$ indices
moves at least $r_i-k+t_i$ from the initial segment. Thus
\begin{equation}\label{incidence}
 \sum_i t_i(m-R_i-k+t_i)\le k(m-k).
\end{equation}
We claim $\sum_i u_i h_i<0$ for $h_i=t_i-k\rho_i$, which suffices.
Otherwise $\sum_i h_i\ge-\sum_i|h_i|/39$ by centering the weights
at $39/40$. The left side of \eqref{incidence} expands to
\[
 k(m-k)\sum_i(1/4-\eta_i^2)
 +\sum_i[m/2+(2k-m)\eta_i]h_i+\sum_i h_i^2.
\]
Set $l=\min(k,m-k)$, $M=\max(k,m-k)$, $z=l/M$ in this calculation.
If $k\le m/2$, then $-l\rho_i\le h_i\le l(1-\rho_i)$.
Otherwise $-l(1-\rho_i)\le h_i\le l\rho_i$.
Thus $|h_i|\le l(1/2+|\eta_i|)$, improving to $l(1/2-|\eta_i|)$
when $(2k-m)\eta_i h_i<0$.
After division by $lM$ we obtain a lower bound by the sum, over
$b=|\eta_i|$, of
\[
 1/4-b^2-(1+z)(1/2+b)/78-(1-z)b(1/2-b).
\]
This is affine in $z$. Both endpoint values decrease with $b$.
At $b=17/200$ the value at zero is $1/5$ and that at one is larger.
Since $z>0$, the sum exceeds one, a contradiction.

A zero relation can therefore be realized at some odd size, while its
absence excludes every odd optimum. For an explicit example put
\[
 u=(1,1,1,1,\alpha),\qquad
 \alpha=\frac{24}{25}+\sum_{k=3}^\infty 2\,5^{-k!}.
\]
The base-five expansion is not eventually periodic. Its truncation
$p/q$ at $k$ has $q=5^{k!}$ odd and $p$ even with $0<p<q$.
The first four odd entries $(-p+1,-1,1,-1)$ sum to $-p$.
Taking last entry $q$ gives $A_q\le3q\,5^{-(k+1)!}$.
At $m=6q+1$ the upper bound \eqref{arithmetic} beats every inverse power
along this sequence, as required by Theorem~\ref{th:main}.
\end{proof}

\subsection{Precision and scope}
For rational weights clear denominators and divide by their common
divisor. A primitive integer list has an all-odd relation precisely when
its sum is even, by writing $z=\mathbf1+2b$ and using B\'ezout.
Otherwise $A_M$ is bounded above and below by positive constants and
$E_2(e)=\Theta(e^{1/4})$. Both rational behaviors occur
densely within this family by prescribing numerator parities on a fine
grid with at least one odd entry. For algebraic weights in a number
field of degree $D$ without an all-odd relation, clear fixed denominators
to algebraic integers. The product of the conjugates of a nonzero
integer combination then has absolute value at least one and the other
$D-1$ factors are $O(M)$. This gives $A_M\gtrsim M^{1-D}$ and
$E_2(e)=O(e^{1/(4D)})$. The implied constant depends on the weights.

For computable real coefficients, deciding exact Bell-pair extraction
at zero loss ($E_2(0)=0$) is impossible in general in the usual
approximation-oracle model. Given a machine,
use $u=(1,1,1,1,\alpha)$ with $\alpha=24/25$ until a halt at step $t$,
in which case define it instead as $24/25+2^{-t-10}\sqrt2$.
This defines a uniformly computable real by finite simulation to the
requested precision. In the no-halt case the primitive list has even
sum, while the halt case is irrational and has no all-odd relation.
Deciding $E_2(0)=0$ would decide halting. This says nothing about decidability
for arbitrary matrices specified by exact rational or algebraic numbers.

\section{Scope}
The rank and entropy costs require simultaneous constraints on the score
and on optimal extractability. A mixture with classical local flags
already behaves differently. Take one of the CHSH examples in
\cite{CKS,Val} at $S_0>2$ with fidelity $1/2$ and mix it with an ideal
pair, labeling the branch locally on both sides. The optimal fidelity
is the weighted mean of the branch optima by restriction and controlled
channels. For any positive weight of the first branch this violates the
pure line. Without readable flags even separate optimal maps for each
component need not be compatible. We leave mixed quantitative
classification, reconstruction of measurement actions and the exact
CHSH boundary at intermediate ranks outside Theorem~\ref{th:exact}
open. The CHSH argument gives no classification of all measurement optimizers.

\end{document}